\pdfoutput=1
\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1.08in]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\definecolor{ink}{RGB}{24,61,95}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\QS}{\widetilde{\mathfrak S}}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\AAa}{\mathcal A}
\newcommand{\F}{\mathcal F}
\newcommand{\EE}{\mathcal E}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\VV}{\mathcal V}
\newcommand{\LL}{\mathcal L}
\newcommand{\KK}{\mathcal K}
\newcommand{\CC}{\mathcal C}
\newcommand{\Fl}{\operatorname{Fl}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Fil}{\operatorname{Fil}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}

\newcommand{\gr}{\operatorname{gr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\inv}{\operatorname{Inv}}
\newcommand{\pos}[2]{+_{#1}[#2]}
\newcommand{\negc}[2]{-_{#1}[#2]}
\newcommand{\row}[2]{[#1;#2]}
\newcommand{\markrow}[2]{#1\!:\!#2}
\newcommand{\coef}{c_{\mathbf u}^{w,d}}
\newcommand{\st}{\operatorname{st}}
\newcommand{\af}{\mathrm{af}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\one}{\mathbf 1}
\title[Layered matchings for quantum Schubert products]%
{Layered matchings for quantum Schubert products\\
and affine Grassmannian homology}
\author{Matthew J. Samuel}
\date{}
\begin{document}
\begin{abstract}
We represent a specified coefficient in a product of any number of
type~A quantum Schubert polynomials by one polynomial-size determinant.
Its coefficient matrix in two alphabets has rank equal to the
requested integer over every field and for every choice of distinct
marks on the source line. For two factors this gives a counting rule
by perfect matchings and Lam's parity test. We use the determinant
to give a multiplicity-one criterion and binomial product formulas
for a class of interval diagrams, including a closed formula for
every product in rank three. Testing a unary threshold is in
$\mathrm{RP}$, whereas testing a binary threshold is
$\mathrm{PP}$-complete under polynomial-time Turing reductions.
Small coefficients can be computed exactly with high probability
without an a priori bound.

The determinant compares two independent maps to a flag variety.
In characteristic zero the comparison sections interpolate on one
general fiber, even when it is empty. The determinant is the inverse
tensor of a trace pairing on two constant direct images.
In arbitrary characteristic
the kernel induces a perfect pairing on every nonempty finite
fiber of the open incidence. Such a fiber recovers the full
kernel precisely when its scheme-theoretic length equals the
coefficient.
We apply the formula to partial flags, $k$-Schur products, affine
Stanley expansions and genus-zero conformal block ranks in type~A.
\end{abstract}
\maketitle

\section{Introduction}
How much of a Schubert problem can one recover from a determinant?
The determinant of a tangent map can detect a transverse solution.
We replace the tangent map by a comparison of \emph{two independent
solutions to two different incidence problems}. The resulting
polynomial has two alphabets. The rank of its coefficient matrix
recovers the number of solutions to one general problem.

Let $\QS_u$ denote the single quantum Schubert polynomial of
Fomin, Gelfand and Postnikov \cite{fomin1997quantum}. For $r\ge2$
and $\mathbf u=(u_0,\ldots,u_{r-1})$ write
\begin{equation}\label{eq:product}
 \prod_{e=0}^{r-1}\QS_{u_e}(x)=\sum_{w,d}\coef\,q^d\QS_w(x),
 \qquad q^d=\prod_i q_i^{d_i}.
\end{equation}
Here the indices are permutations of finite support, $d$ is a finitely
supported sequence of nonnegative integers, and $x_i,q_i$ have
degrees one and two, respectively. Fix $n\ge2$ with the requested
permutations in $S_n$ and $d_i=0$ for $i\ge n$. We use composition
from right to left. Write $w_0$ for the reversal in $S_n$ and
$\ell$ for inversion number. We need only consider
\begin{equation}\label{eq:size}
                  \sum_e\ell(u_e)=\ell(w)+2|d|,
          \qquad |d|=\sum_{i=1}^{n-1}d_i .
\end{equation}
Only the term in question, not every term in \eqref{eq:product},
must fit in rank $n$ \cite[Lemma~8.5 and Corollary~8.6]{splitAndersonChen}.
For two inputs $u,v$ we write $c_{u,v}^{w,d}$. This is the three-point invariant for
$u,v,w_0w$. With more inputs the marked source curve is
\emph{fixed}. We do not integrate over the positions of the marks.

In the ordinary product, Lam \cite{splitLam} places the inversions
of $u$ and $v$ in the inversion diagram of $w$. Each placement
gives a source word and a target word. A source word counts if
some set of target words occurs an odd number of times with it
and an even number of times with every preceding source word.
In positive degree a bijection to the inversions of $w$ is
impossible: there are $2|d|$ too many source boxes. We keep
the parity test and change the graph on which the two words
are read.

The diagrams in our graph are those of the inputs and $w_0w$.
Write $d_0=d_n=0$ and
\[
 a_i=d_{i-1}-d_i,\qquad H=\max_i a_i-\min_i a_i,\qquad
 N=\binom n2,\qquad s=N+2|d|.
\]
For each interval $i<j$ there are two lists of $H+1$ positions.
Some positions must be matched internally, leaving $s$ positions
for the diagrams. The contribution of $ij$ to this excess
is $1+a_j-a_i$. It can be negative. Edges shortening an interval
at either end allow another interval to supply the missing positions.

\begin{theorem}[Layered matching rule]\label{th:main}
For two factors satisfying \eqref{eq:size}, form the graph of
Section~\ref{sec:rule} at $0,1,\infty$. Then
\[
 \boxed{\displaystyle
 c_{u,v}^{w,d}=\#\{\text{odd source words of its perfect matchings}\}.}
\]
Any fixed total order of the source words works. More precisely,
the integer matrix of signed matching counts by the two words has
rank $c_{u,v}^{w,d}$ over every field. All its nonzero Smith
invariants are one.
\end{theorem}

\begin{theorem}[One determinant for any number of factors]\label{th:many}
Assume \eqref{eq:size}. Fix any field $K$ and $r$ distinct
finite marks $\zeta_0=0,\zeta_1=1,\zeta_2,\ldots,\zeta_{r-1}$
in $K$. Use infinity for the output. The weighted graph in
Section~\ref{sec:rule} gives a matrix $A_{\boldsymbol\zeta}(X,Y)$
of size $b=2N(H+1)$, with entries of degree at most two. Then
\[
 \boxed{\displaystyle
 \rk_K\left([Y^\beta X^\alpha]\det A_{\boldsymbol\zeta}(X,Y)
                        \right)_{\beta,\alpha}=\coef .}
\]
In particular the rank is independent of the configuration of
distinct marks, not just constant for generic configurations.
\end{theorem}

Multiplying one factor at a time would sum over intermediate
permutations and multidegrees. Theorem~\ref{th:many} uses none
of them. For fixed $n,d$, even the size of the determinant
is independent of the number of factors. The number of rows
of its \emph{coefficient matrix} need not be small.

For example, for $u=v=32154$, $w=23451$ and $d=(1,1,0,0)$,
the parity matrix has just four nonzero rows. The third is the
sum of the first two, and the fourth repeats the second. The
first two are independent, giving
\[
                 [q_1q_2\QS_{23451}]\,\QS_{32154}^{\,2}=2 .
\]
Section~\ref{sec:rule} gives the words and the full matrix up to
repetition of columns. Section~\ref{sec:checks} returns to the
same coefficient from the geometry.

\subsection{Consequences}
The same determinant gives both closed formulas and algorithms.
\begin{itemize}
\item \emph{Multiplicity from interval data.}
In rank three put
$p_i=\sum_e [u_e(i)>u_e(i+1)]-[w(i)>w(i+1)]-2d_i+d_{3-i}$
for $i=1,2$, summing over the inputs. Subject to \eqref{eq:size},
\[
 \coef=\begin{cases}
 \binom{p_1+p_2}{p_1},&p_1,p_2\ge0,\\
 0,&\text{otherwise}.
 \end{cases}
\]
The two numbers measure how many columns the intervals $12$
and $23$ must take from $13$. In higher rank the analogous
choices need not be independent. Section~\ref{sec:thin} gives
a criterion for a product of binomial coefficients and computes
an interacting case where that product is too large.
\item \emph{Small coefficients can be computed without enumerating
the words.} For $c=\coef$, a single sample of $l^2$ numerical
determinants gives $\min(l,c)$ with high probability. Doubling
$l$ gives an algorithm that never overestimates and returns $c$
with probability at least $1-\epsilon$, in time polynomial in
the input, $c+1$ and $\log(1/\epsilon)$. The distinction between
the \emph{value} and the bit length matters: even for two inputs
and $q^d=q_1$ or $q_1\cdots q_{n-1}$, exact evaluation is
$\#\mathrm P$-hard and testing oddness is ${\oplus}\mathrm P$-complete
(Theorem~\ref{th:bit}).
\item \emph{The same determinant works in affine Schubert calculus.}
By the Peterson isomorphisms, one subtraction of translations
reduces a $k$-Schur product coefficient to the rank problem.
A sorting step treats the expansion of an arbitrary affine
Stanley function in affine Schur functions. The determinant
size does not grow with the absolute lengths of the affine
translations when rank and number of factors are fixed.
\item \emph{A single lift suffices for partial flags.}
The inputs remain unchanged and only the output and degree
are lifted, even in a long product. In particular, Witten's
dictionary gives a determinantal rank formula for genus-zero
type~A conformal blocks. In Section~\ref{sec:applications} a
single determinant of size $90$ gives the number $42$ both
as a coefficient of a fifteen-factor quantum product in rank
six and as a conformal block rank.
\end{itemize}

\subsection{Relation to other rules}
Our normalization is the linear quantization of
\cite{fomin1997quantum}. In a standard elementary monomial,
replace the factor $e_j(x_1,\ldots,x_i)$ by $[z^{i-j}]\Delta_i(z)$,
where $\Delta_0=1$, $\Delta_1=z+x_1$ and
\[
 \Delta_i(z)=(z+x_i)\Delta_{i-1}(z)+q_{i-1}\Delta_{i-2}(z)
                 \quad(i\ge2).
\]
There is one factor for each $i$, allowing $j=0$. Applying this
linear map to the ordinary Schubert polynomial gives $\QS_u$.
Quantization is not assumed to preserve products.

The quantum Pieri rules of Ciocan-Fontanine and Postnikov
\cite{ciocan1999partial,postnikov1999quantum} describe products
by special classes. The quantum-to-classical results of
Buch, Kresch and Tamvakis \cite{buch2003gwgrass} and Leung and Li
\cite{leung2012classical} identify many invariants with classical
intersection numbers. For arbitrary factors, iterated quantum
Pieri multiplication can be combined with a signed expansion of
one factor \cite{samuelquantum}. In contrast, the positive
formula of \cite{qpSamuel} for quantum double products uses
standard monomials of an incidence ideal. The present rule treats
the single product directly. It uses neither an initial ideal
nor a prior calculation of a smaller structure constant.

For two inputs at $d=0$ our determinant reduces by a triangular
change of variables to Lam's placement determinant
(Proposition~\ref{prop:classical}). The all-field rank statement
in this case is Lam's Theorem~1.6 \cite{splitLam}.
Lam's proof uses Kra\'skiewicz--Pragacz modules and Watanabe's
results on them \cite{splitWatanabeKP,splitWatanabeTensor}.
Spink and Tewari \cite{splitST} give another nonnegative formula
for ordinary multiplication. The note \cite{qpPechenik},
communicated by Pechenik, also gives a two-sided determinant
over $\mathbb Q$ for ordinary type~A triples and proposes a
deterministic polynomial-time vanishing test.

\subsection{Two independent maps}
There are two useful precedents for comparing maps. In the
Grassmannian quantum Horn problem, Belkale studies maps of
bundles subject to conditions at the marks \cite{qpHorn}.
In his proof of strange duality for generic curves, Belkale
uses an invertible evaluation matrix of theta sections to prove
linear independence \cite[Proposition~2.3]{qpDuality}.
Our problem also requires a converse: no further independent
sections should appear when the outside flags are allowed to vary.
For points $x,y$
of the incidence of maps and outside flags, the bundle on the
source line is
\[
 \VV_{xy}=\big(\End(V)\otimes\OO_{\PP^1}\big)/
                  \Fil(\AAa^y,\AAa^x).
\]
Here $\Fil$ consists of maps preserving the steps of the two
flags. Global sections are compared at the fixed marks. The
resulting determinant $D(x,y)$ has a line factor from each
argument. The two lists in the graph arise from writing a
section on the two affine charts of $\PP^1$.

In characteristic zero, let $t_1,\ldots,t_c$ be the solutions
for one general tuple of outside flags. We prove the interpolation
identity
\begin{equation}\label{eq:intro-interp}
            D(x,z)=\sum_{i=1}^c
                \frac{D(x,t_i)D(t_i,z)}{D(t_i,t_i)} .
\end{equation}
The kernel is diagonal and nonsingular on this fiber. That
observation alone only bounds the rank \emph{below}. For the
opposite inequality we show that evaluation on this fiber is
injective on an entire space of sections. When $c=0$, the
incidence can still have positive-dimensional special fibers;
the empty sum in \eqref{eq:intro-interp} is part of the theorem.
When solutions coalesce on a finite fiber of length $c$,
contraction against a functional on the fiber replaces division
by the pointwise Jacobians. This retains the infinitesimal
directions even in positive characteristic (Theorem~\ref{th:artin}).
In characteristic zero the two spaces of sections are dual
without choosing a fiber. Multiplication followed by relative
trace gives the pairing; $D$ gives its inverse. This is a
duality on the incidence space, not an identification of these
spaces with generalized theta functions.

Sections~\ref{sec:rule} and~\ref{sec:consequences} give the
combinatorics. Sections~\ref{sec:incidence}--\ref{sec:lower}
identify the determinant and prove the lower bound in every
characteristic. Section~\ref{sec:transfer} gives a point
calculation that applies without a finiteness assumption.
Sections~\ref{sec:compact} and~\ref{sec:boundary} verify that
the needed sections extend across the boundary.
Section~\ref{sec:upper} proves \eqref{eq:intro-interp},
Theorems~\ref{th:main} and~\ref{th:many} and the direct image
duality. Section~\ref{sec:thin} computes multiplicities by
splitting the determinant. Sections~\ref{sec:affine}
and~\ref{sec:applications} give the affine and partial-flag
applications.

\section{The two-color graph}\label{sec:rule}
Set
\[
  J_r=\{0,\ldots,r-1,\infty\},\qquad
  \sigma_e=u_e\ (e<\infty),\qquad \sigma_\infty=w_0w,
 \qquad
 \zeta_\infty=\infty .
\]
Write
\[
  \inv(\sigma)=\{(p,q):p<q,\ \sigma(p)>\sigma(q)\}.
\]
Thus $\sum_{e\in J_r}\ell(\sigma_e)=s$. We write $ij$ for
the pair $(i,j)$, $i<j$. All levels and exponents below are
integers. A blank label is denoted by $1$.

\subsection{Positions and rows}
The two vertex sets of the bipartite graph are called columns
and rows. For each $ij$ introduce
\[
\begin{array}{lll}
  \text{columns}&\pos{ij}{k},\ \negc{ij}{k}&0\le k\le H,\\
  \text{internal rows}&\row{ij}{t}&a_j-H\le t\le a_i+H.
\end{array}
\]
In addition introduce a \emph{marked row} $\markrow{e}{pq}$
for each $pq\in\inv(\sigma_e)$, $e\in J_r$.
There are $2H+1+a_i-a_j$ internal rows at $ij$. Since
\begin{equation}\label{eq:excess}
 \sum_{i<j}(1+a_j-a_i)
 = N+\sum_{i=1}^n(2i-n-1)a_i=N+2|d|,
\end{equation}
the number of rows equals the number of columns,
$b=2N(H+1)$.

\subsection{Edges}
Letters belong to two disjoint alphabets $X$ and $Y$. An
internal letter has a level subscript, as in $X_{ij,t}$.
A marked letter has a superscript, as in $X^e_{ij}$.
Equal symbols always mean the same letter, even on different
edges. For marked letters use $X^e_{ii}=Y^e_{ii}=1$.

The following table gives every edge to an internal row. A
restriction in the third column is in addition to the vertex
ranges. In particular the last two lines have strict inequalities
on the level $t$ of the \emph{letter}.
\begin{equation}\label{eq:edges}
\begin{array}{llll}
 \toprule
 \text{column}&\text{internal row}&\text{restriction}&\text{label}\\
 \midrule
 \pos{ij}{k}&\row{ij}{a_i+k}&&1\\
 \negc{ij}{k}&\row{ij}{a_j-k}&&1\\
 \pos{ij}{k}&\row{lj}{t+k}&i<l<j,\quad a_i<t<a_l&Y_{il,t}\\
 \negc{ij}{k}&\row{il}{t-k}&i<l<j,\quad a_l<t<a_j&X_{lj,t}\\
 \bottomrule
\end{array}
\end{equation}
The last two edges shorten the interval on the left and on
the right, respectively. For instance, if $a_2=-1$ and $a_3=1$,
the edge from $\pos{24}{1}$ to $\row{34}{1}$ has label $Y_{23,0}$.

For a marked row $\markrow{e}{pq}$ take all $ij$ with
$i\le p<q\le j$. Use the following columns, with the indicated
label on every such edge for the two-factor rule:
\begin{equation}\label{eq:marked}
\begin{array}{c|ccc}
 \text{row}&\markrow{0}{pq}&\markrow{1}{pq}&\markrow{\infty}{pq}\\
 \hline
 \text{column}&\pos{ij}{0}&\pos{ij}{k}\ (0\le k\le H)&\negc{ij}{0}
\end{array}
\qquad
 \text{label }X^e_{qj}Y^e_{ip}.
\end{equation}
For each further finite mark $e$ use the same columns as at
$1$, multiplying the label at level $k$ by the scalar $\zeta_e^k$.
Equivalently at every finite mark the entry is
$\zeta_e^k X^e_{qj}Y^e_{ip}$ on $\pos{ij}{k}$, with $0^0=1$
and zero entries omitted. The mark \emph{index} $e$ is part
of a letter; the mark \emph{position} $\zeta_e$ is not.

\begin{definition}[Words and oddness]\label{def:odd}
A placement is a perfect matching. Its \emph{source word} is the
sorted list of all $Y$-letters on the chosen edges, and its
\emph{target word} is the sorted list of all $X$-letters. Omit
blanks and retain repetitions. Fix total orders of letters and
of source words. A source word $\beta$ is \emph{odd} if there
exists a set of target words $\mathcal T$ such that the number
of placements with source $\beta$ and target in $\mathcal T$
is odd, and the corresponding number is even for each source
word preceding $\beta$.
\end{definition}

For $r=2$ this finishes the rule: count the odd source words
once each. For additional marks the scalar weights require
the refinement below.

\subsection{Two matrices of different sizes}
Choose orders of the rows and columns of the graph. Form a
$b$-by-$b$ matrix $A(X,Y)$ by entering the labels as monomials,
with a zero for an absent edge. Negate the labels of all
\emph{internal} edges from minus columns, and no other labels.
Let
\begin{equation}\label{eq:graph-det}
 D(X,Y)=\det A_{\boldsymbol\zeta}(X,Y)
       =\sum_{\beta,\alpha} M_{\beta,\alpha}Y^\beta X^\alpha .
\end{equation}
Here $Y^\beta$ is the product of the letters in $\beta$;
likewise for $X^\alpha$. $M$ is the \emph{word matrix}. Its
entries sum the scalar weights of the matchings with the
determinant sign and the indicated edge signs. Changing the
vertex orders affects only an overall sign. We suppress
$\boldsymbol\zeta$ when the positions are fixed.

For two factors over $\FF_2$ the signs disappear. A set $\mathcal T$ in
Definition~\ref{def:odd} is the support of a linear functional
on the row vectors of $M$ in their ambient coordinate space.
Such a functional exists exactly when row $\beta$ is outside the
span of its predecessors. Consequently the number of odd words
is $\rk_{\FF_2}M$. It is the rank of $M$, \emph{not} the rank
of $A(X,Y)$, that is asserted to be the coefficient.

\paragraph{A binary word test for arbitrarily many factors.}
Take $K=\FF_{2^h}$ with $h=\lceil\log_2 r\rceil$, choose any
distinct finite marks as in Theorem~\ref{th:many}, and fix an
$\FF_2$-basis $b_1,\ldots,b_h$ of $K$. Make $h$ labeled
copies of every target word. Choose a subset of the pairs
$(\alpha,j)$ so obtained. For each matching ending at a
chosen pair, record the $h$ bits of its scalar weight times
$b_j$, once for each chosen copy of its target. For source
$\beta$ take the parity in each bit position separately.
Count $\beta$ if some choice gives a nonzero bit vector at
$\beta$ and the zero vector at every predecessor.

Indeed, the chosen copies of $\alpha$ specify an arbitrary
element of $K$ by adding their $b_j$'s. This is the test for
independence over $K$ from the preceding rows. It counts one
word per pivot over $K$, \emph{not} $h$ words per pivot.
For $r=2$ it is exactly Definition~\ref{def:odd}.

\begin{example}[A single interval]\label{ex:two}
For $u=v=21$, $w=12$ and $d=(1)$, we have $a=(-1,1)$
and $H=2$. The internal levels of $12$ are $-1,0,1$.
There is one marked row at each of $0,1,\infty$.
Figure~\ref{fig:two} shows the unique matching. Both words
are empty, so the empty source word is odd.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.35cm,y=.49cm,
 vertex/.style={circle,inner sep=1.65pt,fill=ink},
 used/.style={ink,line width=1.25pt},other/.style={black!45,densely dashed}]
 \foreach \i/\lab in {0/{\pos{12}{0}},1/{\pos{12}{1}},2/{\pos{12}{2}},
                       3/{\negc{12}{0}},4/{\negc{12}{1}},5/{\negc{12}{2}}}{
    \node[vertex,label=left:{\small$\lab$}] at (0,-\i) {};
 }
 \foreach \i/\lab in {0/{\markrow{0}{12}},1/{\markrow{1}{12}},
                       2/{\row{12}{1}},3/{\markrow{\infty}{12}},
                       4/{\row{12}{0}},5/{\row{12}{-1}}}{
    \node[vertex,label=right:{\small$\lab$}] at (3,-\i) {};
 }
 \foreach \i/\j in {0/5,0/1,1/4,2/1,3/2}
    \draw[other] (0,-\i)--(3,-\j);
 \foreach \i in {0,...,5} \draw[used] (0,-\i)--(3,-\i);
 \node[font=\footnotesize] at (0,.95) {Columns};
 \node[font=\footnotesize] at (3,.95) {Rows};
\end{tikzpicture}
\caption{The $q_1\QS_{12}$ term of $\QS_{21}^2$.
Solid edges are chosen. All edge labels are blank.}
\label{fig:two}
\end{figure}

\begin{example}[Three matchings, one odd word]\label{ex:three-match}
Take $u=1324$, $v=1432$, $w=1342$ and $d=(0,1,0)$.
Then $a=(0,-1,1,0)$ and $\sigma_\infty=4213$.
Repeatedly match a vertex of degree one and remove both
endpoints. Of the $36$ pairs to be matched this forces $33$.
The only nonblank forced edge goes from $\negc{13}{1}$ to
$\row{12}{-1}$ and has label $X_{23,0}$. With
$y=Y_{23,0}$ and $y'=Y^1_{23}$, the remaining unsigned entries are
\[
\begin{array}{c|ccc}
  &\pos{24}{0}&\pos{24}{1}&\pos{34}{0}\\ \hline
 \row{34}{1} &0&y&1\\
 \markrow{1}{24} &1&1&0\\
 \markrow{1}{34} &y'&y'&1
\end{array}
\]
The first row can use the middle column, leaving a unique
completion, or the last column, leaving two completions.
The three products are $X_{23,0}y$, $X_{23,0}y'$,
$X_{23,0}y'$. Hence $y$ is the only odd source word, giving
$[q_2\QS_{1342}]\,\QS_{1324}\QS_{1432}=1$.
\end{example}

\begin{example}[A coefficient of two]\label{ex:five}
Let $u=v=32154$, $w=23451$, $d=(1,1,0,0)$. Now
$a=(-1,0,1,0,0)$, $H=2$ and $b=60$. Write $y=Y_{13,0}$.
The nonzero part of the parity matrix has four rows and $66$
columns. There are three distinct columns, each repeated $22$
times:
\[
\begin{array}{c|ccc}
\toprule
 \text{source word}&\text{type A}&\text{type B}&\text{type C}\\
\midrule
 Y^0_{14}y   &1&0&1\\
 Y^0_{34}y^2 &0&1&1\\
 Y^1_{14}y   &1&1&0\\
 Y^1_{34}y^2 &0&1&1\\
\bottomrule
\end{array}
\]
The first two rows in the displayed order are odd and the others
are not. Notice that $Y^0_{34}y^2$ uses the \emph{same} internal
letter twice. Distinguishing copies by their positions in the
graph would change the parity test.
\end{example}

\paragraph{Computing the table.}
For clarity, the examples can be reproduced by the following
recursion. For a subgraph let $P$ be the set of word pairs
of odd multiplicity, starting with the singleton consisting of
two empty words for the empty graph. Choose any remaining row.
For each incident edge delete its endpoints, compute $P$ for
the smaller graph, and insert the letters of the edge into
each resulting pair. Take the symmetric difference of the
resulting sets. This is expansion along one row in characteristic
two. One can store answers by the two remaining vertex sets.

\section{Consequences of the graph}\label{sec:consequences}
\subsection{Interval inequalities}
Let $J$ be a set of pairs $ij$ closed under taking nonempty
subintervals $pq$ with $i\le p<q\le j$. All neighbors of columns
over $J$ are internal or marked rows over $J$. Comparing the
two sizes gives a necessary condition for a perfect matching:
\begin{equation}\label{eq:hall}
  \sum_{e\in J_r}|\inv(\sigma_e)\cap J|
       \ \ge\ \sum_{ij\in J}(1+a_j-a_i).
\end{equation}
In particular, writing $\epsilon_i(x)=[x(i)>x(i+1)]$ and
taking $J=\{(i,i+1)\}$ gives
\[
  2d_i-d_{i-1}-d_{i+1}+\epsilon_i(w)
                    \le\sum_{e=0}^{r-1}\epsilon_i(u_e).
\]
For two factors this recovers the quantum descent inequality
\cite{leung2012classical,samuelquantum}. Equality in
\eqref{eq:hall} forces every matching to pair the columns over
$J$ with exactly the rows over $J$. This splits the determinant
into two factors up to sign; repeated letters across the two
factors must still be identified.

\subsection{The ordinary specialization}
For an $n$-by-$n$ matrix $P$, write $[P]_{<}$ for its strictly
lower triangular part. For each mark let $X^e,Y^e$ be the upper
unitriangular matrices of its letters.

\begin{proposition}\label{prop:classical}
For two factors at $d=0$, setting $X^\infty=Y^\infty=\one$ preserves the
coefficient rank over every field. The specialized graph gives
Lam's placements, with the diagonal letters suppressed.
\end{proposition}
\begin{proof}
At $H=0$ the internal equations identify the two copies of
each interval with opposite coefficients. Eliminating one
copy leaves, up to sign, the determinant of the linear map
on a strictly lower triangular variable $P$ with outputs
\[
            (X^e P Y^e)_{qp},\qquad pq\in\inv(\sigma_e).
\]
The change $P\mapsto[(X^\infty)^{-1}P(Y^\infty)^{-1}]_{<}$
has determinant one: in order of interval length it is triangular
with diagonal one. Upper triangular terms discarded here never
contribute to a lower entry. This removes the two matrices at
infinity and replaces the others by $X^e(X^\infty)^{-1}$ and
$(Y^\infty)^{-1}Y^e$. The substitutions are separate in the
two alphabets. They cannot increase the coefficient rank, and
specializing the infinity variables back to the identity recovers
the original two-mark expression. Thus the ranks agree.

The identity rows at infinity use exactly the intervals of
$\inv(w_0w)$, leaving $\inv(w)$ for the other two marks. A box
$pq$ in factor $e$ can now be placed at $ij$ precisely when
$i\le p<q\le j$. The letters $Y^e_{ip},X^e_{qj}$ record $i$
in source row $p$ and $j$ in source column $q$. Missing diagonal
letters are restored uniquely from the row and column lengths.
Restoring the letters and taking Lam's row and column orders
recovers his word pairs and hence his odd-word test
\cite[Definitions~1.1--1.2]{splitLam}. This identification
uses the definitions, not the classical rank theorem.
\end{proof}

\subsection{Capped ranks and exact evaluation}
For ordinary Schubert products in the classical Lie types,
Pak and Robichaux \cite[Theorem~1.1]{qpPakRobichaux} give a
randomized polynomial-time nonvanishing test. For ordinary
type~A triples, Hodges and Yin \cite[Corollary~1.8]{splitHY}
put polynomially bounded thresholds in $\mathrm{NP}$. In that
case the sampling argument below can already be applied to
Lam's determinant \cite{splitLam}. Theorem~\ref{th:many} makes
it available at a prescribed quantum multidegree for an entire
product. We sample the determinant itself, not its monomials.

We will use the following elementary rank observation both here
and in the proof. Over an infinite field the \emph{separation
rank} of a polynomial $D(X,Y)$ is the least $a$ in an expression
$\sum_{i=1}^a f_i(X)g_i(Y)$. It equals the rank of its coefficient
matrix by ordinary matrix factorization. It also equals the
largest rank of a matrix $(D(x_i,y_j))$ of values on two finite
lists. Indeed independent functions have an invertible evaluation
matrix on a suitable list, as is seen by adding one point at a
time. Conversely a maximal invertible evaluation minor and the
bordered-minor identity express the kernel as a sum of that many
separated functions. This argument works also for rational
functions on dense opens of irreducible varieties, taking
general points. Multiplying by nonzero functions of the two
arguments separately or pulling back by independent dominant
parameterizations leaves the rank unchanged. For finite ground
fields we may first extend to the algebraic closure.

\begin{lemma}[Capped evaluation]\label{lem:cap}
Let $c=\coef$ and fix distinct marks in a finite field $K$.
Choose the $2l$ assignments $X_1,\ldots,X_l,Y_1,\ldots,Y_l$
independently and uniformly over $K$. For the evaluation matrix
$E_l=(D(X_i,Y_j))_{i,j=1}^l$ and the capped value
$c_l=\min(l,c)$ we have
\[
 \rk E_l\le c_l,\qquad
 \Pr(\rk E_l<c_l)\le 2bc_l/|K|.
\]
\end{lemma}
\begin{proof}
Evaluation multiplies the word matrix on its two sides by
matrices of monomial values, so cannot increase its rank.
If $c_l>0$, the leading $c_l$-rowed minor is a nonzero polynomial
in the assignments by Theorem~\ref{th:many} and the evaluation
criterion over the algebraic closure. It has degree at most
$2bc_l$, since each entry is a determinant of size $b$ with
entries of degree at most two. Apply the polynomial identity
bound \cite{schwartz1980probabilistic,zippel1979probabilistic}.
\end{proof}

\begin{theorem}[Thresholds and exact evaluation]\label{cor:rp}
For an explicit list of one-line permutations and a multidegree,
the following statements hold.
\begin{enumerate}
\item Testing $c\ge l$ for a positive threshold $l$ in unary
is in $\mathrm{RP}$.
\item Without a supplied bound on $c$, a randomized algorithm
returns an integer in $[0,c]$ equal to $c$ with probability
at least $1-\epsilon$. Its running time is polynomial in the
input length, $c+1$ and $\log(1/\epsilon)$. In particular it
runs in randomized polynomial time on every family with
polynomially bounded coefficients.
\end{enumerate}
\end{theorem}
\begin{proof}
First check \eqref{eq:size}. It bounds $2|d|$ by $rN$, so
the graph has polynomial size. For the first assertion take
a binary extension with at least $r$ elements and more than
$4bl$ elements. Accept exactly when $E_l$ is invertible.

For the second assertion use sizes $l=1,2,4,\ldots$.
At each stage take a fresh sample over a binary field of size
at least $\max(r,16bl^2)$. Stop at the first singular $E_l$
and return its rank. The algorithm always stops by the first
size greater than $c$, even on a bad random tape. It never
overestimates. By Lemma~\ref{lem:cap} the probability of
any deficient rank, conditional at each stage on getting
there, is bounded in total by
$\sum_{j\ge0}1/(8\cdot 2^j)=1/4$. Repeat independently and
return the maximum of $\lceil\log_4(1/\epsilon)\rceil$ trials
for $0<\epsilon<1$.

Taking the smallest suitable powers of two, the extension
degrees are $O(\log(r+bl+2))$. Even exhaustive search for an
irreducible polynomial of that degree has polynomial cost in
$r,b,l$. There are $O(\log(c+2))$ stages per trial. With
ordinary elimination the numerical determinants and ranks
cost in total
\[
                 O\big((c+1)^2 b^3+(c+1)^3\big)
\]
field operations per trial, by geometric summation. Reading
the inputs, preparing the fields and sampling also have the
asserted polynomial bit complexity.
\end{proof}

\begin{remark}
The sample gives more than a number. On success, for any
nonsingular $c$-rowed evaluation submatrix $P=(D(x_i,y_j))$,
the bordered-minor identity gives the polynomial factorization
\[
      D(X,Y)=(D(X,y_j))_j\,P^{-1}\,(D(x_i,Y))_i^{\mathsf T},
\]
with the lists written as rows. Here the remaining variables
are formal. The geometric interpolation formula will instead
give a diagonal $P$ with intrinsically paired arguments.
\end{remark}

\subsection{The cost of a binary threshold}
Each successful threshold test has a short certificate when
$l$ is small: give the assignments making $E_l$ nonsingular.
Checking this certificate uses $l^2$ numerical determinants
even though the threshold takes only $O(\log(l+1))$ bits.
Already at $n=3$ there are coefficients
$\binom{2h}{h}$ with $4h$ factors (Corollary~\ref{cor:three}).
At $d=0$ the bounds in the next theorem are immediate from the
signed count of Pak and Robichaux \cite{splitPR} and the hardness
results of Hodges and Yin \cite{splitHY}. What we add is the
signed count for quantum products and the persistence of
hardness at a fixed positive degree.

\begin{theorem}[Exact evaluation, parity and binary thresholds]\label{th:bit}
With the input convention of Theorem~\ref{cor:rp}, exact evaluation
is in $\mathrm{GapP}$ and is $\#\mathrm P$-hard under
polynomial-time metric reductions. Testing whether $c$ is odd
is ${\oplus}\mathrm P$-complete under polynomial-time many-one
reductions, and testing $c\ge l$ with $l$ in binary is
$\mathrm{PP}$-complete under polynomial-time Turing reductions.
The hardness statements hold already for two inputs, both
with $q^d=q_1$ and, separately, with $q^d=q_1\cdots q_{n-1}$.
\end{theorem}
\begin{proof}
\emph{Signed witnesses.}
We give the $\mathrm{GapP}$ upper bound, that is, a difference
of two polynomial-time witness counts. Compare the ordinary
case in \cite{splitPR}. Write $\partial_i^y=(1-s_i)/(y_i-y_{i+1})$
acting on the $y$ variables, with the numerator applied first.
With the recurrence for $\Delta_i$ in the introduction,
\[
  \QS_u(x)=\left.
     \partial_{u w_0}^y\prod_{j=1}^{n-1}\Delta_{n-j}(y_j)
                                      \right|_{y=0}.
\]
Indeed at $q=0$ the product is $F=\prod_{i+j\le n}(x_i+y_j)$.
Since $\partial_i^x F=\partial_{n-i}^y F$, transferring
$\partial_{u^{-1}w_0}^x$ to the other variables reverses the
word and conjugates each reflection by $w_0$, giving
$\partial_{u w_0}^y$. Now quantize the elementary factors
coefficientwise in $y$.

Choose a term at each step of the recurrence and of each
divided difference in a fixed reduced word. On a monomial
the latter gives zero or a list of monomials of one sign,
of length the absolute difference of the two exponents.
Keep only terms surviving $y=0$. Writing $\sigma^v$ for the
Schubert classes in the rank-$n$ quantum ring, replace each
$x_i$ by $\sigma^{s_i}-\sigma^{s_{i-1}}$, with
the second term zero at $i=1$, and choose a term of quantum
Monk multiplication at each step \cite{fomin1997quantum}.
Starting at the identity and retaining only the requested
degree and output gives the signed count. Each factor uses
$O(n^2)$ choices, with polynomially bounded exponents and
lists. Encoding indices in fixed-width fields with unique
padding counts each branch once. This gives the claimed gap.
Modulo two the signs disappear, and the sign test
$c-l+1>0$ is in $\mathrm{PP}$ by the gap characterization
\cite{qpGap} (the binary integer $l$ itself counts integers
in $[0,l)$).

\emph{Two positive degrees.}
Write $\oplus$ for block sum and $e_1$ for the first unit
multidegree. Then
\[
     c_{21\oplus u,\,21\oplus v}^{12\oplus w,\,e_1}
                  =c_{u,v}^{w,0}.
\]
At position one both inputs descend and the output ascends;
the degree pairing there is two. The quantum reduction of
\cite[Theorem~2.7(2)]{huang2015equivariant} swaps the first two
positions in both inputs and subtracts $e_1$. The ordinary
placement problem now has two unused leading positions in
all three diagrams, which can be deleted.

For the other reduction take $u,v,w\in S_{n-2}$,
$\widehat u=1\oplus u\oplus1$, and similarly for $v,w$.
Let $o=(2,3,\ldots,n,1)$ in one-line notation. Then
\[
 c_{o\widehat u,\,o^{-1}\widehat v}^{\widehat w,\,(1,\ldots,1)}
                    = c_{u,v}^{w,0}.
\]
Indeed Postnikov's twisted cyclic shift \cite[\S4, Corollary~11]{qpCyclic}
sends $\sigma^x$ to
$(\prod_{i=x^{-1}(n)}^{n-1}q_i)\sigma^{ox}$. Since it commutes
with all multiplications and sends the unit to $\sigma^o$,
it is multiplication by $\sigma^o$. Apply it first to
$\sigma^{\widehat u}$ and then, by associativity, to
$\sigma^{o^{-1}\widehat v}$. The weights are respectively
$1$ and $q_1\cdots q_{n-1}$. Taking the indicated coefficient
again leaves an ordinary problem with unused end positions.

Both reductions preserve the integer exactly. Apply
\cite[Theorem~1.1 and Corollary~1.2]{splitHY} for metric
hardness (one query and polynomial-time postprocessing)
and parity hardness. Finally $c\le b!$ since the word rank
cannot exceed the number of matchings. Thus polynomially many
binary threshold queries recover the integer by binary search
after the size test. This gives $\mathrm{PP}$-hardness under
Turing reductions, since an exact $\#\mathrm P$ count suffices
to decide a majority test.
\end{proof}

The parity in Definition~\ref{def:odd} concerns matchings with
specified words, not the parity of the resulting rank. Neither
the sampling algorithm nor the signed count gives a
polynomial-time verifier for an individual odd word or proves
unrestricted $\#\mathrm P$ membership.

\section{An incidence of maps and flags}\label{sec:incidence}
Let $V$ be an $n$-dimensional vector space, $G=\Fl(V)$ the
variety of flags of subspaces, $B=G^{r+1}$, and $m=(r+1)N$. Unless
specified otherwise we work over an algebraically closed field
of arbitrary characteristic. Write $\gr_i A=A_i/A_{i-1}$.
A parameterized map to $G$ is a flag of subbundles
$\AAa_\bullet$ of $V\otimes\OO_{\PP^1}$, with
$\AAa_n=V\otimes\OO_{\PP^1}$. Its multidegree is $d$ when
\[
     \deg(\det\AAa_i^\vee)=d_i,\qquad
     \deg(\gr_i\AAa)=a_i .
\]

At mark $e$ write $p_e(i)=n+1-\sigma_e(i)$. The required open
relative position of a map flag $A$ and an outside flag $F$
means that there is a basis $v_1,\ldots,v_n$ in which
\begin{equation}\label{eq:adapted}
 A_j=\langle v_i:i\le j\rangle,\qquad
 F_k=\langle v_i:p_e(i)\le k\rangle .
\end{equation}
For fixed $A$ this is a Schubert cell of dimension
$N-\ell(\sigma_e)$ in the space of $F$'s. For fixed $F$
it imposes codimension $\ell(\sigma_e)$ on $A$. For instance,
if $F$ is the flag of the last coordinate spaces, the coordinate
flag of $\sigma_e$ belongs to this cell of $A$'s. Taking $F$
to be the flag of the first coordinate spaces at infinity
gives the upper triangular cell of $w$.

Fix the smooth marked line
$C_{\boldsymbol\zeta}=(\PP^1;(\zeta_e)_{e\in J_r})$.
Let $S^\circ$ consist of degree-$d$ maps and outside flags
in the open positions \eqref{eq:adapted} at those points. Write
$x=(\AAa^x,(\F^x_e)_{e\in J_r})$ for a point and
$\pi:S^\circ\to B$ for the projection remembering the outside
flags. Define the degree of this projection to be zero if it
is not dominant, and its generic length otherwise.

\subsection{Fixing the source}
Write $\st$ for stabilization after forgetting the map.
In characteristic zero the coefficient of the small quantum
product is
\begin{equation}\label{eq:fixed}
 \coef =
 \int_{\overline{\mathcal M}_{0,r+1}(G,d)}
  \st^*[C_{\boldsymbol\zeta}]\,
  \prod_{e\in J_r}\mathrm{ev}_e^*[\,\Omega_{\sigma_e}\,].
\end{equation}
Here $\sigma^u=[\Omega_u]$ denotes the Schubert class of
codimension $\ell(u)$, and $[C_{\boldsymbol\zeta}]$ is the class of a
point of $\overline M_{0,r+1}$. To see the formula, push the
product of evaluations to $\overline M_{0,r+1}$. Its codimension
there is zero by \eqref{eq:size}. Its value at a point can
therefore be computed on a trivalent tree. By the splitting
axiom \cite{qpKM,splitFultonPandharipande}, each vertex gives a
three-point invariant, each internal edge contracts two dual
Schubert bases, and the degrees at the vertices sum to $d$.
This is precisely the coefficient obtained by parenthesizing
the product and pairing with $\sigma^{w_0w}$. The projection
from the stable polynomial ring to rank $n$ is multiplicative:
indices outside $S_n$ and parameters $q_i$ for $i\ge n$ are
killed \cite[Lemma~8.5 and Corollary~8.6]{splitAndersonChen}.
This proves \eqref{eq:fixed}. For $r>2$ deleting the point
class from \eqref{eq:fixed} would give a different question.

We record why restricting to a fixed smooth pointed curve
preserves the transversality of the boundary. A curve stabilizing
to $C_{\boldsymbol\zeta}$ has a unique component mapping
isomorphically to this line. Every attached tree carries at
most one mark. On the surviving component each of the $r+1$
positions is either a mark or the attachment of a tree carrying
that mark. These positions are distinct. Varying them on this
component, modulo its three automorphism parameters, gives all
$r-2$ deformations of $C_{\boldsymbol\zeta}$ without smoothing
any nodes. Thus stabilization on the stack of prestable curves
is smooth here and on every node stratum: the node parameters
are independent in the deformation space of pointed nodal curves
\cite{qpCurves}, and the differential already surjects on
the stratum. Maps lift over these deformations by the $H^1$
vanishing below. In particular the fixed-source locus is smooth
in characteristic zero, with the same independent smoothing
parameters. The stratum dimension calculation works over any
algebraically closed field.

\begin{proposition}\label{prop:degree}
The open incidence is smooth of dimension $m$. For every
configuration of distinct marks in every characteristic the
degree of $\pi$ is $\coef$.
\end{proposition}
\begin{proof}
We compare the lengths over two generic points, not the numbers
of geometric points. There is no transversality assumption in
positive characteristic.

\smallskip\noindent\emph{An integral model.}
Take the flag scheme $G_{\ZZ}=\Fl(\ZZ^n)$ and
$B_{\ZZ}=G_{\ZZ}^{r+1}$. For the map flag $A$ and outside flag $F$
at $e$, impose the closed conditions
\[
 \dim(A_i\cap F_j)\ge r_e(i,j),\qquad
 r_e(i,j)=\#\{h\le i:p_e(h)\le j\}.
\]
These mean vanishing of the minors of size $i-r_e(i,j)+1$
of $A_i\to V/F_j$. Over any field their support is the relative
Schubert variety, with open cell given by equality throughout.
On the equality locus Gaussian elimination with invertible
pivots gives the relative cell scheme over $\ZZ$: locally in
$A$ it is affine space of dimension $N-\ell(\sigma_e)$.
Let $U_r=M_{0,r+1,\ZZ}$ be the configuration space of smooth
marked lines, with $0,1,\infty$ normalized. It is the open in
affine $(r-2)$-space obtained by inverting all differences of
finite positions. Use the closed conditions at the evaluations
on the stack of stable maps over $U_r$ under $\st$.
This gives a proper incidence
$\overline{\mathcal I}\to U_r\times B_{\ZZ}$ by
\cite[Theorem~2.8 and \S\S2.5--2.6]{qpAO}, using a projective
embedding and the locally constant individual degrees. Its
smooth-domain part with all relative positions open is a
scheme: the three distinguished sections trivialize the line.

The infinitesimal action of $\GL_n$ generates the relative
tangent bundle of $G_{\ZZ}$. Its pullback to a rational tree
has $H^1=0$, by normalization and removal of leaves using
surjectivity of evaluation at the attaching point. This is
the obstruction group for lifting a map with a lift of its
source fixed. In particular the scheme of parameterized maps
is smooth over $\ZZ$; its fiber dimension by Riemann--Roch is
$s$, since the pulled-back tangent bundle has graded pieces
of degrees $a_j-a_i$ for $i<j$. Now \eqref{eq:excess} and the
relative cell charts give smoothness of the open incidence
over $U_r$ of relative dimension $s+(m-s)=m$.

\smallskip\noindent\emph{Exclusion of the boundary.}
Over any fixed geometric point of $U_r$, a nonempty stratum
of maps with $l$ nodes and fixed component degrees $d_v$ has
dimension
\[
  \sum_v (N+2|d_v|)+(r+1+2l)-3(l+1)-Nl-(r-2)=s-l .
\]
Indeed start with parameterized components, add the special
points, divide by reparameterizations, glue at the nodes and
fix the stabilized curve as above.
Removing a leaf at a time gives the gluing codimension $N$
per node, since a single evaluation is locally trivial by the
group action and local sections of $\GL_n\to G$. The count
includes degree-zero components. Finite stabilizers, even if
nonreduced, have dimension zero. The outside flags add at
most $m-s$ dimensions, strictly fewer on any smaller cell.
Hence every stratum outside $S^\circ$ has image of dimension
less than $m$. This argument applies separately in each
characteristic, and the generic fiber is finite or empty.

\smallskip\noindent\emph{Specialization in both the marks and
the characteristic.}
Remove from $U_r\times B_{\ZZ}$ the proper image of the discarded
loci, then the locus of positive-dimensional fibers of the
remaining proper morphism. On the resulting open $W$ the
incidence is a proper quasi-finite scheme, hence finite.
Crucially, $W$ meets \emph{every} geometric configuration fiber
in a dense open of the outside flags, by the preceding count.

The finite morphism over $W$ is flat. Indeed its source and
target are smooth over $U_r$ of equal relative dimension $m$.
At a closed point of $W$ a regular parameter system in the
target remains a system of parameters at each point above it,
by finiteness and equality of dimensions. It is a regular
sequence there by Cohen--Macaulayness. Thus the finite module
is free locally on the regular base by the local flatness
criterion (equivalently, miracle flatness). This suffices
since the nonflat locus is closed and $W$ is Jacobson.
The rank is constant because $W$ is an open of an integral
scheme. No flatness of the incidence over the discarded locus
has been assumed.

In characteristic zero the length over general outside flags
is \eqref{eq:fixed}: the fixed-source locus is smooth of the
expected dimension, convexity gives its ordinary fundamental
class and the flag conditions are general translates
\cite{splitFultonPandharipande}. This determines the constant
rank over $W$, and therefore the generic length at every
configuration, also when the geometric fiber is nonreduced.
\end{proof}

\section{The comparison determinant}\label{sec:comparison}
The usual tangent bundle compares a flag with itself. To obtain
two alphabets we compare a flag of bundles at $y$ with one at
$x$, without requiring $\pi(x)=\pi(y)$.

\subsection{The kernel}
For flags $A,A'$ let $\Fil(A',A)$ be the maps taking $A'_i$
into $A_i$ for every $i$. For $x,y\in S^\circ$ put
\begin{align*}
 \VV_{xy}&=(\End(V)\otimes\OO_{\PP^1})/\Fil(\AAa^y,\AAa^x),
 &\EE_{xy}&=H^0(\PP^1,\VV_{xy}),\\
 \QQ_{xy,e}&=\End(V)/
 \big(\Fil(\AAa^y(e),\AAa^x(e))+\Fil(\F^y_e,\F^x_e)\big),
 &\QQ_{xy}&=\bigoplus_e\QQ_{xy,e}.
\end{align*}
The first quotient is globally generated, with graded pieces
$\Hom(\gr_i\AAa^y,\gr_j\AAa^x)$ for $i<j$. Thus
$\dim\EE_{xy}=s$. In independently adapted bases the second
quotient retains coordinate $(j,i)$ precisely when $i<j$
and $p_e(i)<p_e(j)$, that is, when $ij\in\inv(\sigma_e)$.
It follows that $\dim\QQ_{xy}=s$. Define
\begin{equation}\label{eq:kernel}
 D(x,y)=\det\big[A_{xy}:\EE_{xy}\longrightarrow\QQ_{xy}\big],
 \qquad \LL_{xy}=\det\QQ_{xy}\otimes(\det\EE_{xy})^{-1},
\end{equation}
where $A_{xy}$ evaluates a section at the marks and takes
the further quotients. We use $D$ also in \eqref{eq:graph-det};
the identification is proved below.

\begin{lemma}\label{lem:lines}
Up to fixed one-dimensional spaces, $\LL_{xy}=L(x)\otimes R(y)$
for lines on $S^\circ$. On the diagonal there is an isomorphism
\begin{equation}\label{eq:adjunction}
          L\otimes R\simeq\omega_{S^\circ/B}
          :=\omega_{S^\circ}\otimes\pi^*\omega_B^{-1}.
\end{equation}
Under it $D(t,t)$ is the Jacobian of $\pi$ up to sign. If
$x\ne y$ and $\pi(x)=\pi(y)$ then $D(x,y)=0$.
\end{lemma}
\begin{proof}
In $\det\QQ_{xy,e}$ each inversion $pq$ contributes the line
$\gr_q\AAa^x(e)\otimes\gr_p\AAa^y(e)^\vee$, since the changes
of adapted bases are triangular. For $\det\EE$ take the determinant
of cohomology of the filtration of $\VV$. In families
$\gr_i\AAa^y=\OO(a_i)\otimes l_i(y)$ by evaluation after
twisting to degree zero. Thus each piece contributes the constant
determinant of cohomology of $\OO(a_j-a_i)$ times
$(l_j(x)\otimes l_i(y)^\vee)^{1+a_j-a_i}$. This separates the
two arguments, including when the exponent is negative.

At $t$ the normal space of a relative-position orbit in $G\times G$
is the quotient by the sum of the two flag stabilizers: take the
difference of infinitesimal motions modulo these stabilizers.
The variations of the outside flags alone surject onto the
marked normal spaces. Consequently we have an exact sequence
\[
 0\longrightarrow T_t S^\circ\longrightarrow
 \EE_{tt}\oplus T_{\pi(t)}B\longrightarrow\QQ_{tt}
 \longrightarrow0
\]
with first summand mapping by $A_{tt}$. Taking determinants
proves \eqref{eq:adjunction} and identifies the two Jacobians.
For distinct points over the same outside flags the class of
the identity in $\EE_{xy}$ maps to zero in $\QQ_{xy}$.
It is nonzero, since otherwise the flags of subbundles would
coincide and the two points would be equal, since the source
positions are fixed.
\end{proof}

\subsection{Two charts and a finite range of powers}
\begin{proposition}\label{prop:graph}
The open incidence is geometrically irreducible. In separated
frames the kernel \eqref{eq:kernel} has separation rank equal to
the rank of the coefficient matrix in \eqref{eq:graph-det}.
\end{proposition}
\begin{proof}
Trivialize a filtered bundle on the two affine charts of $\PP^1$
with coordinates $z,z^{-1}$. Use frames respecting the filtration.
The transition from the second frame to the first has diagonal
$z^{a_i}$. For the first argument take the upper triangular
transition $T_X$ with
\begin{equation}\label{eq:transition}
    (T_X)_{ii}=z^{a_i},\qquad
    (T_X)_{ij}=\sum_{a_i<t<a_j}X_{ij,t}z^t\quad(i<j).
\end{equation}
Use $T_Y$ with independent letters for the second. To see that
these parameters suffice, eliminate in order of increasing
$j-i$. The two upper unitriangular frame changes in position $ij$
allow subtraction of
$z^{a_j}k[z]+z^{a_i}k[z^{-1}]$, with $k$ the ground field.
They do not alter shorter intervals. The powers left over
are exactly those in \eqref{eq:transition}.

The underlying rank-$n$ bundle $W$ has degree zero. Triviality
is open by the criterion $H^0(W(-1))=0$. The open is nonempty:
attach a chain of simple Schubert lines to a constant map
from $C_{\boldsymbol\zeta}$ away from the marks, translated
through successive attaching points, with $d_i$ lines of each
type. Smooth the tree keeping the stabilized curve fixed, as
in Section~\ref{sec:incidence}. For $d=0$ take a constant map.
Choosing a global frame of the trivial bundle is a $\GL_n$-torsor
over this open. At each mark use upper unitriangular changes of
basis $(X^e)^{-1}$ and $Y^e$ from the local frames to adapted
bases in the two arguments. Such changes produce every outside
flag of the required position, by \eqref{eq:adapted}. The
parameters on each side therefore dominate $S^\circ$ and also
prove its geometric irreducibility.

Represent sections on the two charts by strictly lower triangular
matrices $P(z)$ and $Q(z^{-1})$. Use the first frame on the
target and second frame on the source on the overlap. The
gluing equation is
\begin{equation}\label{eq:cech}
                     [P T_Y-T_X Q]_{<}=0.
\end{equation}
At entry $ji$ the two terms of the same interval are
$z^{a_i}P_{ji}$ and $-z^{a_j}Q_{ji}$. A coefficient of $z^k$
in $P_{ji}$ contributes also to entry $jl$ with weight
$Y_{il,t}$ at power $t+k$, $i<l<j$. A coefficient of $z^{-k}$
in $Q_{ji}$ contributes to entry $li$ with weight
$-X_{lj,t}$ at power $t-k$. These are precisely
\eqref{eq:edges} with the internal signs. The remaining equations
are the specified lower entries of $X^eP(\zeta_e)Y^e$ at the
finite marks and $X^\infty Q(0)Y^\infty$ at infinity. This
gives \eqref{eq:marked} and explains the factor $\zeta_e^k$
at a finite mark.

For completeness we justify truncation of this \v Cech complex.
In the two chart terms keep powers $z^k,z^{-k}$ for
$0\le k\le H$. In overlap entry $ji$ keep powers
$a_j-H,\ldots,a_i+H$. These spaces form a subcomplex. For
instance $a_i<t<a_l$ implies
$a_j-H\le t+k\le a_l+H$ in entry $jl$; the minus case is
the reverse inequality with the other endpoint fixed.
Filter by interval length. The off-diagonal terms shorten
intervals, so on a graded piece the differential is
\[
          (P_{ji},Q_{ji})\longmapsto
                    z^{a_i}P_{ji}-z^{a_j}Q_{ji}.
\]
Modulo the finite subcomplex the discarded tails map
bijectively to the discarded overlap powers, one at either end.
The quotient is acyclic by the finite filtration.

\smallskip\noindent\emph{The determinant frame.}
A pointwise identification of kernels would not suffice: an
uncontrolled scalar depending jointly on $X,Y$ could change
the coefficient rank. Write $C_H^0\xrightarrow{\delta}C_H^1$
for the finite complex just constructed. We compare its power
frame in $\det C_H^0\otimes(\det C_H^1)^{-1}$ with the graded
frame of Lemma~\ref{lem:lines}.

First consider one graded piece $ij$. The two lists of overlap
powers contributed are $[a_i,a_i+H]$ and $[a_j-H,a_j]$.
At a power $t$ in just one list, a single column cancels a
row with entry $\pm1$. For $a_i\le t\le a_j$ let $p,q$
be the corresponding two basis vectors. The row is $(1,-1)$,
so use $(p+q,p)$ as basis. This has determinant $-1$ and
leaves $p+q$ as the section $z^{t-a_i}$ in the first chart.
For $a_j<t<a_i$ neither column is present; the remaining row
is the cohomology class $z^{t-a_i}$ in $H^1(\OO(a_j-a_i))$
in the first frame. Its determinant occurs in the denominator.
These are exactly the ordinary power bases, including the case
$a_j-a_i=-1$ when both cohomology groups vanish.

To compare the pieces simultaneously, work over the entire
affine space of transition coefficients in \eqref{eq:transition}
over $\ZZ$, \emph{before} restricting to trivial underlying
bundles. The two transitions always define filtered bundles
$W_X,W_Y$. Use $\Hom(W_Y,W_X)/\Fil(W_Y,W_X)$ in place of
$\VV_{xy}$. The discarded-tail argument works over the polynomial
ring, so the finite free complex represents the derived direct
image on this whole affine space. Its determinant and the product
of the graded determinants are identified by multiplicativity
for the interval filtration \cite{qpDet}. On each quotient the
two local frames of the graded lines are the standard ones of
$\OO(a_j)$ and $\OO(a_i)$. The previous calculation gives a
nowhere-vanishing frame of each graded determinant. The power
frame of the finite complex and the resulting product frame
are therefore two frames of the same line on the \emph{whole}
parameter space. Their ratio is a unit of a polynomial ring
over $\ZZ$, necessarily $\pm1$. This comparison uses the
determinant of the complex, not a splitting of $H^0$ into
the $H^0$'s of the graded pieces.

On the trivial-bundle open, $\delta$ is surjective because
$H^1(\VV_{xy})=0$. Take a basis of its kernel followed by
lifts of an overlap basis. In this basis the stacked overlap
and evaluation matrix has blocks
\[
          \begin{pmatrix}0&\one\\ A_{xy}&*\end{pmatrix}.
\]
The determinant of the basis change is precisely accounted for
by $\det\ker\delta=\det C_H^0\otimes(\det C_H^1)^{-1}$.
The marked frame changes are unitriangular and act trivially
on the graded lines. Finally, comparing any chosen graded frames
with rational frames of $l_j(x)$ and $l_i(y)$ introduces only
factors from the first and second parameter spaces separately,
with exponents as in Lemma~\ref{lem:lines}. The rank observation
of Section~\ref{sec:consequences} now applies.
\end{proof}

\section{A simple zero and the lower bound}\label{sec:lower}
We construct a comparison of two point tests. The first is on
the space of outside flags; the second remembers the map as
well. We will use this construction twice, once on the finite
generic fiber and once on a proper compactification.

Fix $x\in S^\circ$. On $B$ let $\mathcal P_x$ be the direct
sum over the marks of $\End(V)/\Fil(F_e,\F^x_e)$, with $F_e$
the variable outside flag. The identity class $v$ cuts out
the point $\pi(x)$ simply. Indeed its vanishing is equality
of the $r+1$ flags, also in families. Denote its pullback
by $\pi^*v$. There is a surjection $\pi^*\mathcal P_x\to\QQ_{xt}$.
The identity class $u_x$ in $\EE_{xt}$ and $\pi^*v$ have
the same image in $\QQ_{xt}$. Define
\begin{equation}\label{eq:test}
\begin{aligned}
 \KK_x&=\ker\big(\EE_{xt}\oplus\pi^*\mathcal P_x
                  \xrightarrow{\,A_{xt}-\mathrm{proj}\,}\QQ_{xt}\big),\\
 \rho&=(u_x,\pi^*v),\qquad
 \nu:\KK_x\longrightarrow\pi^*\mathcal P_x,\qquad \nu\rho=\pi^*v .
\end{aligned}
\end{equation}
Both bundles in $\nu$ have rank $m$. Splitting the surjection
locally shows that $\det\nu=\pm D(x,t)$ under the determinant
identification
\[
      \pi^*\det\mathcal P_x\otimes(\det\KK_x)^{-1}=\LL_{xt}.
\]
The section $\rho$ cuts out $x$ simply: vanishing of $u_x$ says
the identity takes every subbundle of the variable map into
the corresponding fixed one. The inclusions are equalities,
also over dual numbers by reduction modulo the maximal ideal.
Vanishing of $\pi^*v$ then gives the same outside flags. Thus
the $m$ entries of $\rho$ are parameters at the point.

\begin{proposition}\label{prop:lower}
Over any field with the prescribed distinct marks, the rank
of $M$ is at least $\coef$.
\end{proposition}
\begin{proof}
We may extend to an algebraically closed field $k$. Suppose
$c=\coef>0$. By Propositions~\ref{prop:degree}
and~\ref{prop:graph}, $E=k(S^\circ)$ is an extension of
$K=k(B)$ of degree $c$. Take $x$ to be the generic point
over $E$. Restrict \eqref{eq:test} to
$\operatorname{Spec}(E\otimes_K E)$, where $\pi^*v=0$.
Multiplication by the adjugate gives $(\det\nu)\rho=0$. The
entries of $\rho$ generate the diagonal ideal, since their common
zero scheme is the simple diagonal point. Thus, in separated
frames, the restricted determinant is killed by
$a\otimes1-1\otimes a$ for every $a\in E$.

We check nonvanishing in the diagonal localization. Let $T$ be
the regular local ring of $S^\circ_E$ at $x$ before imposing
the fiber equations. Both $\rho$ and $\nu\rho$ are systems of
parameters, the latter since the fiber is finite. The quotient
map $T/(\nu\rho)\to T/(\rho)$ induces an injection on
$\Ext^m_T(-,T)$: lower Ext vanishes on finite-length modules,
by a composition series and the Koszul resolution of the
residue field. On the two Koszul resolutions the injection
is $1\mapsto\det\nu\bmod(\nu\rho)$. This proves nonvanishing;
compare the complete-intersection duality in \cite{qpKMTW}.

Contract this nonzero tensor against all $K$-linear functionals
on the second copy of $E$. The image in the first copy is an
ideal of $E$, since multiplication can be transferred to the
second factor by the diagonal relations. It is nonzero, hence
all of $E$. The restricted tensor has rank $[E:K]=c$.
A separated expression on $S^\circ\times S^\circ$ restricts
term by term to the generic fiber: each nonzero denominator
from one argument alone becomes a unit in $E\otimes_K E$.
Thus restriction cannot increase the rank.
The result follows from Proposition~\ref{prop:graph}.
\end{proof}

For a separable extension the diagonal test of
Lemma~\ref{lem:lines} would suffice. The preceding argument
retains the full length even when the geometric generic fiber
is nonreduced.

\section{Transferring evaluation at a point}\label{sec:transfer}
For the upper bound we work in characteristic zero. The desired
statement is that a section of the appropriate comparison line is
determined by its values on one general fiber. One cannot prove
this by counting the points of the fiber: an a priori larger
space of sections could restrict to the same functions there.
We give a trace calculation which also applies when the general
fiber is empty.

In this section only, let $\pi:S\to B$ be any morphism of
smooth proper connected spaces of dimension $m$ over an
algebraically closed field of characteristic zero. Here $B$ is
a variety and $S$ may be a Deligne--Mumford stack. The individual
points used for evaluation on $S$ are in the locus with trivial
stabilizers. Write $\omega_\pi=\omega_S\otimes\pi^*\omega_B^{-1}$.
For a line bundle $\mathcal N$ on $B$, Serre duality \cite{qpNironi}
defines
\begin{equation}\label{eq:trace}
 T_{\mathcal N}:H^0(S,\omega_\pi\otimes\pi^*\mathcal N)
                      \longrightarrow H^0(B,\mathcal N)
\end{equation}
as the dual of pullback on $H^m(B,\omega_B\otimes\mathcal N^{-1})$.
Off the image of $\pi$, the value of $T_{\mathcal N}$ is zero. Over a
finite \'etale neighborhood it is a sum of evaluations on the
fiber with nonzero weights in local frames. Both facts follow
by pulling back the class dual to point evaluation: its support
is empty in the first case and consists of disjoint simple points
in the second. In particular $T_{\mathcal N}=0$ for a nondominant map.

\begin{lemma}[Point transfer]\label{lem:transfer}
Let $x\in S$, $b_0=\pi(x)$. Let $P$ on $B$ and $E$ on $S$
be bundles of rank $m$ with sections $v,\rho$ cutting out the
single reduced points $b_0,x$, respectively. Suppose that
$\nu:E\to\pi^*P$ satisfies $\nu\rho=\pi^*v$. Put
\[
      L_x=\pi^*\det P\otimes(\det E)^{-1},\qquad
      d_x=\det\nu .
\]
For $\gamma\in H^0(S,\omega_\pi\otimes L_x^{-1}\otimes\pi^*\mathcal N)$
we have
\begin{equation}\label{eq:transfer}
          T_{\mathcal N}(d_x\gamma)(b_0)=0
                  \quad\Longleftrightarrow\quad \gamma(x)=0 .
\end{equation}
In fact the two values correspond under a fixed isomorphism
of one-dimensional fibers. The fiber through $x$ need not be
finite.
\end{lemma}
\begin{proof}
For a section $a$ of a rank-$m$ bundle $P'$ put the Koszul
complex $K(a)=[\bigwedge^m(P')^\vee\to\cdots\to\OO]$ in
degrees $-m,\ldots,0$. It has a map from $\OO$ into the term
in degree zero and a projection onto $(\det P')^\vee[m]$.

We use excision in the following form. A morphism in the derived
category \emph{from} a perfect complex with cohomology supported
on a closed set $Z$ is determined on any open neighborhood of
$Z$, and any morphism there extends uniquely. Indeed the derived
sheaf Hom is zero on the complement of $Z$; use
Mayer--Vietoris for the two-open cover.

Choose a generator
\[
 \epsilon_{b_0}:K(v)\simeq k_{b_0}\longrightarrow
                            (\omega_B\otimes\mathcal N^{-1})[m].
\]
On a neighborhood of $b_0$ take the bottom projection followed
by a local identification of $(\det P)^\vee$ with
$\omega_B\otimes\mathcal N^{-1}$. It represents a generator since the
projection represents $1$ modulo the parameters in the dual
Koszul complex. Excision extends this morphism globally. Its
composite with $\OO_B\to K(v)$ is dual to evaluation against a
nonzero covector on $\mathcal N_{b_0}$, by the Serre pairing with
$\Hom(\mathcal N^{-1},k_{b_0})$.

Pull back $\epsilon_{b_0}$ in the derived category. Since the
Koszul terms are locally free, its source is $K(\pi^*v)$.
Consider the composite
\begin{equation}\label{eq:via-base}
 K(\pi^*v)\xrightarrow{\ \mathbf L\pi^*\epsilon_{b_0}\ }
 \pi^*(\omega_B\otimes\mathcal N^{-1})[m]
                   \xrightarrow{\ d_x\gamma\ }\omega_S[m].
\end{equation}
In the chosen frame near $\pi^{-1}(b_0)$, this is also
\begin{equation}\label{eq:via-point}
 K(\pi^*v)\xrightarrow{\,K(\nu^\vee)\,}K(\rho)
       \longrightarrow(\det E)^\vee[m]
                   \xrightarrow{\ \gamma\ }\omega_S[m].
\end{equation}
Indeed the chain map induced by $\nu^\vee$ is the identity
in degree zero and the determinant in degree $-m$. The last
two arrows of \eqref{eq:via-point}, considered as one morphism
from $K(\rho)$, extend by excision at $x$. The two morphisms
from $K(\pi^*v)$ thus agree globally by excision at the
\emph{whole fiber}.

Only now precompose with $\OO_S\to K(\pi^*v)$ and take the
trace. Expression \eqref{eq:via-base} pairs the left side
of \eqref{eq:transfer} with the chosen covector. In
\eqref{eq:via-point} the degree-zero map gives
$\OO_S\to K(\rho)\simeq k_x$. The remaining morphism represents
$\gamma(x)$ in point frames; its pairing with the quotient
$\OO_S\to k_x$ is nondegenerate. This proves the lemma.
\end{proof}

The order of these operations matters. The literal composite
of the inclusion and bottom projection on a single open set
would be zero for $m>0$. Excision applies before precomposition,
when the source is still supported on the fiber. Also,
$K(\pi^*v)$ cannot in general be replaced by the structure
sheaf of the underived fiber.

\section{Extending the comparison}\label{sec:compact}
We return to the incidence of Section~\ref{sec:incidence}.
We need a smooth proper $S$ on which \eqref{eq:test} is defined
for fixed $x$ in the open and the lines of Lemma~\ref{lem:lines}
can be compared with $\omega_\pi$. The same symbol $\pi$ will
denote the extension to $S$.

\subsection{Retaining the required spaces at the marks}
Fix the positions once more, and put
\[
 \mathfrak M=\overline{\mathcal M}_{0,r+1}(G,d)
       \times_{\overline M_{0,r+1}}\{[C_{\boldsymbol\zeta}]\}.
\]
Write $\mathrm{ev}_e:\mathfrak M\to G$ for its evaluations.
In characteristic zero this is a smooth proper Deligne--Mumford
stack with normal crossings boundary in smooth charts, by
convexity and the fixed-source argument in
Section~\ref{sec:incidence}. We construct $S$ over $\mathfrak M$
by resolving only the relative-position conditions.

Fix a reference flag $A^*$ with stabilizer $B_+\subset\GL(V)$.
For the moment take $A=A^*$. At mark $e$ let $O_e$ be the cell
of outside flags $F$ in position \eqref{eq:adapted}. Write
$p=p_e$ and consider the spaces
\begin{equation}\label{eq:flag-spaces}
       J_j=A_{j-1}\cap F_{p(j)-1},\qquad
       C_i=V/(A_i+F_{p(i)}).
\end{equation}
Their dimensions $c_j,r_i$ on $O_e$ are the column and row
lengths of $\inv(\sigma_e)$. In particular the kernels and
quotients in \eqref{eq:flag-spaces} have constant rank there
and define a $B_+$-equivariant morphism
\[
 O_e\longrightarrow W_e:=
    \prod_j\mathrm{Gr}_{c_j}(V)\times
    \prod_i\mathrm{Gr}^{\mathrm{quot}}_{r_i}(V)
\]
to Grassmannians of subspaces and quotients. Let $Z_e$ be a
Bott--Samelson resolution of $\overline O_e$, isomorphic over
$O_e$. Take the graph closure in $Z_e\times W_e$ and a smooth
proper $B_+$-equivariant resolution $\widetilde Z_e$ of this
closure which is an isomorphism over $O_e$. Such a resolution
exists by functorial resolution in characteristic zero
\cite{qpBM}. Denote the map to $G$ by $\rho_e$.

Pull back the tautological subspaces and quotients from $W_e$.
The inclusions
\[
   J_j\subset A^*_{j-1}\cap F_{p(j)-1},\qquad
   A^*_i+F_{p(i)}\subset\ker(V\to C_i)
\]
continue to hold, since each is given by vanishing of bundle
maps. These inclusions, rather than equality on the boundary,
are what we need. In particular $J_j,C_i$ retain their
\emph{original} ranks even where the intersection jumps.

Now vary $A$. Let $P_e=\mathrm{ev}_e^*(\GL(V)\to G)$ be the
right $B_+$-torsor of frames $g_e$ taking $A^*$ to the map
flag at $e$. Define the fiber product over $\mathfrak M$
\[
 S=\mathop{\prod}_{e\in J_r,\ \mathfrak M}
               (P_e\times^{B_+}\widetilde Z_e),\qquad
 \pi\big(([g_e,z_e])_e\big)=\big(g_e\rho_e(z_e)\big)_e .
\]
Here $(g_e b,z_e)$ is identified with $(g_e,bz_e)$. This makes
$\pi$ well defined and transports the subbundles and quotients
to the fixed ambient $V$. The product with all factors restricted
to $O_e$ over the smooth-domain open is precisely $S^\circ$.

Trivializing these torsors gives a product with the $r+1$
smooth proper varieties $\widetilde Z_e$. Hence $S$ is smooth
and proper. Every map in $\mathfrak M$ is smoothable with
stabilization fixed by Section~\ref{sec:incidence}. The open incidence is therefore
dense, and $S$ is integral by Proposition~\ref{prop:graph}.
In the product charts a boundary divisor is either a single flag
divisor or lies over a one-node divisor with general flags in
their open cells. Intersections of these loci have codimension
at least two.

\subsection{The two line bundles}
Write $f:\CC\to S$ for the universal curve, $q:\CC\to\PP^1$
for stabilization to $C_{\boldsymbol\zeta}$, and
$B_i$ for the graded lines of the universal map. Write
$\lambda(W)=\det Rf_*W$ for the determinant of cohomology,
with $H^0$ in the numerator. The following lines extend $L,R$
of Lemma~\ref{lem:lines}, up to constant factors:
\begin{align}
 L&=\bigotimes_{e,i}\det C_{e,i}\ \otimes
      \bigotimes_{i<j}\lambda(B_j\otimes q^*\OO(-a_i))^{-1},
         \label{eq:L}\\
 R&=\bigotimes_{e,j}\det(J_{e,j}^{\vee})\ \otimes
      \bigotimes_{i<j}\lambda(q^*\OO(a_j)\otimes B_i^\vee)^{-1}.
         \label{eq:R}
\end{align}
We have restored the mark subscript on \eqref{eq:flag-spaces}.
Choose frames of the constant determinant lines once. Denote by
\begin{equation}\label{eq:j}
               \Phi:L\otimes R\dashrightarrow\omega_\pi
\end{equation}
the rational identification given by \eqref{eq:adjunction}.

\begin{lemma}\label{lem:extend-test}
Fix $x,z\in S^\circ$. In the variable $t$ the determinants
$D(x,t)$ and $D(t,z)$ extend as sections of $R$ and $L$,
respectively, up to the fixed outside lines. The simple-point
test \eqref{eq:test} extends to $S$ and still has only the
reduced zero $x$. There is also a test with the two arguments
reversed and determinant $D(t,x)$.
\end{lemma}
\begin{proof}
In an adapted basis at the fixed target $x$, the $j$th row
of a map in the marked quotient $\QQ_{xt,e}$ is tested by
restriction to $J_j(t)$. In an adapted basis at the fixed
source $z$, its $i$th column in $\QQ_{tz,e}$ is tested by
projection to $C_i(t)$. Thus each quotient extends as a direct
sum of the indicated dual subbundles or quotient bundles with
constant factors. The maps from $\End(V)$ remain surjective
and kill both flag-preserving subspaces by the inclusions
retained on the graph closure. In particular the surjection
from $\pi^*\mathcal P_x$ in \eqref{eq:test} extends.

On the universal curve pull the fixed maps back by $q$. The
mixed bundles are globally generated on every rational tree,
so $H^1$ vanishes and their direct images are bundles of rank
$s$ by base change. In the fixed-target case the graded pieces
are $B_i^\vee\otimes q^*\gr_j\AAa^x$, $i<j$. In the fixed-source
case they are $B_j\otimes q^*(\gr_i\AAa^z)^\vee$.
Multiplicativity of $\lambda$ now gives exactly the factors
in \eqref{eq:L} and \eqref{eq:R}. This computation is valid
even if individual graded pieces have $H^1$.

All maps and identity sections of \eqref{eq:test} therefore
extend. Suppose $\rho=0$ in \eqref{eq:test} at a geometric point. By base change
$u_x=0$ means that the identity respects every step of the
two flags over the entire source curve. The subbundles have
equal ranks and inject on every fiber, so the variable map is
the fixed map composed with stabilization.

In particular every component contracted in stabilizing the
marked domain is constant as a map. If there are any,
take a connected tree of $l\ge1$ such components attached to
the surviving component. It has one attaching node and at most
one mark, since the stabilized marks are distinct. Summed over
its components the number of special points is at most
$2(l-1)+1+1=2l$. Stability of a constant map on each component
would require at least $3l$. This excludes the whole tree,
including the possibility of internal constant components that
individually have three or more special points.

Now $\pi^*v=0$ gives the same outside flags, already in the
open positions. The resolutions are isomorphisms there, so the
only possible zero is $x$. The calculation on the open in
Section~\ref{sec:lower} shows that its zero scheme is reduced.
With the direction of all comparisons reversed, use the
quotients $C_i$ and the identity in
$\End(V)/\Fil(\F^x_e,F_e)$. Equality of the flags is again
the simple-point condition.
\end{proof}

\section{The boundary orders}\label{sec:boundary}
At a one-node divisor there is exactly one component contracted
by stabilization, since we fixed a \emph{smooth} pointed line.
Call it the tail, and denote its multidegree by $d'$. Call the
tail unmarked if none of the marks lies on it. Define the effective divisor
\[
       U=\sum_{\text{unmarked tail divisors }E}|d'(E)|\,E .
\]
The reason for this correction is that \eqref{eq:j} itself can
have a pole.

\begin{proposition}\label{prop:boundary}
Both one-variable determinants in Lemma~\ref{lem:extend-test}
vanish along $U$ with the indicated multiplicities. The
identification on the open induces injections
\begin{equation}\label{eq:inclusions}
    L(-U)\lhook\joinrel\longrightarrow\omega_\pi\otimes R^{-1},
    \qquad
    R(-U)\lhook\joinrel\longrightarrow\omega_\pi\otimes L^{-1}.
\end{equation}
\end{proposition}

We compute orders of the rational identification, not just
divisor classes. For a rational frame of a line, a zero has
positive order.

\subsection{Outside-flag divisors}
Work at a single mark with the map flag standard. Use upper
unitriangular columns $g_i$ adapted in order $p(i)$, so $F_k$
is spanned by the $g_i$ with $p(i)\le k$. These columns may
be chosen by echelon elimination on the cell. For a divisorial
valuation let $P_k$ be the maximum pole order of the entries
of their normalized wedge for $F_k$. The pivot is $1$, so
$P_k\ge0$, $P_0=P_n=0$. At least one $P_k>0$ over the
boundary: otherwise all original pivots survive, so the
position has not changed.

For $k=p(i)$ define $\alpha_i$ to be the pole order of the
wedge of the $g_j$ with $j<i$, $p(j)<k$. Define $\beta_i$
using the $g_j$ with $j>i$, $p(j)<k$, projected modulo $A_i$.
These wedges again have pivot one, with the empty wedge
allowed. The transported frames of $\det(J_i^\vee)$ and
$\det C_i$ have orders $\alpha_i$ and $\beta_i$. Indeed one
dualizes the first wedge and divides the fixed determinant of
$V/A_i$ by the second. The subspaces retained in the resolution
are precisely the limits of the corresponding wedge lines.

\begin{lemma}\label{lem:minimum}
For $k=p(i)$ one has
$\alpha_i+\beta_i\le\min(P_{k-1},P_k)$.
\end{lemma}
\begin{proof}
Take minors attaining the two pole orders. The first uses rows
strictly before $i$, the second rows strictly after $i$.
In the wedge for $F_{k-1}$ the minor on the union of their
rows is their product up to sign, by block triangularity.
Inserting column $g_i$ and row $i$ gives the same product up
to sign for $F_k$.
\end{proof}

Consequently
\begin{equation}\label{eq:variation}
 \sum_i(\alpha_i+\beta_i)\le
       \sum_{k=1}^{n-1}P_k-\tfrac12\sum_{k=1}^n|P_k-P_{k-1}|.
\end{equation}
In the same frames the ambient canonical form has order
$-2\sum_k P_k$ since, up to a constant determinant,
$\omega_G=(\bigotimes_{k<n}\det F_k)^2$. The cell volume has
order at least $-\sum_k P_k-1$. To see this, the log canonical
line on the Bott--Samelson tower with reduced boundary is the
pullback of $\bigotimes_{k<n}\det F_k$, up to a constant
\cite[Proposition~2.2.7(i)]{brion2005lectures}. At each step the relative
canonical line plus the new section has degree $-1$ on a fiber
and restricts trivially on the section by adjunction. It is
therefore the ratio of the new and old pullbacks of this line,
which proves the formula by induction. A log volume pulls back
to a form with at most a simple pole along any further divisor:
in a wedge of log differentials at most one $dt/t$ survives for
a uniformizer $t$.

In the product chart of Section~\ref{sec:compact}, trivialize
the factors from the map and the other marks over a reduced
affine open $U_0$. The transported frames differ by units on
$U_0\times O_e$. Since $O_e$ is an affine space, these units
come from $U_0$. They may vary with the map but have order
zero along the flag divisor, which dominates $U_0$.

Dividing the cell volume by the ambient canonical form gives
the relative canonical frame. Subtracting the orders of the
two comparison lines via \eqref{eq:variation} yields
\[
              \ord\Phi\ge \tfrac12\sum_k|P_k-P_{k-1}|-1\ge0 .
\]
The last inequality uses both endpoints $P_0=P_n=0$ and
the existence of a positive $P_k$.

\paragraph{A sharp flag divisor, with both line factors nontrivial.}
Take $n=4$, $\sigma_e=3142$, so $p=2413$. The outside flag
has column order $3,1,4,2$. In the standard map flag chart
write
\[
 g_1=e_1,\quad g_2=e_2,\quad
 g_3=e_3+A e_2+B e_1,\quad g_4=e_4+C e_2 .
\]
Set $(A,B,C)=(1,b,c)/\tau$ with $b,c$ general. The three
proper spaces of the flag have successive spanning lists
\[
 (e_2+b e_1+\tau e_3),\quad
 (e_1,e_2+\tau e_3),\quad
 (e_1,e_2+\tau e_3,e_4-c e_3).
\]
At $\tau=0$ this gives the cell of order $2,1,4,3$, with
$b,c$ still free. These are coordinates near its generic point:
the first line recovers $b,\tau$ after normalizing its second
entry, and the third space recovers $c$ modulo the second.
Thus $\tau$ is a uniformizer at the strict transform.

Each of $P_1,P_2,P_3$ is one. The wedge of $g_1,g_3$ gives
$\alpha_4=1$, and $g_3$ modulo $A_1$ gives $\beta_1=1$;
all other orders are zero. The cell volume
$dA\wedge dB\wedge dC$ has order $-4$ in $(\tau,b,c)$,
whereas the ambient frame has order $-6$. Consequently the
order of $\Phi$ is $-4-(-6)-1-1=0$. This is equality in
\eqref{eq:variation} and in the regularity bound.

\subsection{One-node divisors}
Work over a DVR transverse to such a divisor in a smooth chart.
Let $n_{\mathrm{tail}}\in\{0,1\}$ count the original marks on
the tail and put $n_+=2-n_{\mathrm{tail}}$. This is the number
of auxiliary marks needed to stabilize the tail as a pointed
curve. Put $b_i=d'_{i-1}-d'_i$ and set
$Q(d')=\tfrac12\sum_i b_i^2$. The tail has positive degree
by stability, so $Q(d')\ge1$.

\begin{lemma}\label{lem:pole}
The rational identification $\Phi$ of \eqref{eq:j} has order
\begin{equation}\label{eq:pole}
        \ord\Phi=Q(d')-n_+=Q(d')+n_{\mathrm{tail}}-2 .
\end{equation}
\end{lemma}
\begin{proof}
There are two contributions, from the graded lines on the curve
and from deformation of the domain.

\smallskip\noindent\emph{Local model of the contraction.}
We work on the map stack; near the general point of this divisor
the outside flags give smooth cell factors.
Add $n_+$ ordered, distinct auxiliary marks at smooth points of
the tail, away from the original marks and the node. Both
components are now stable as curves. For the extended domain
keep the original configuration fixed after forgetting the
new marks. On this neighborhood write
\[
 \mathfrak M\xleftarrow{\ p_+\ }\mathfrak M^+
        \xrightarrow{\ q_+\ }D_{n_+},\qquad
 D_j=\overline M_{0,r+1+j}\times_{\overline M_{0,r+1}}
                  \{[C_{\boldsymbol\zeta}]\},\quad j=1,2,
\]
for forgetting the auxiliary marks and for retaining just the
pointed curve. The first morphism is smooth of relative
dimension $n_+$: no component is lost on forgetting the marks
as a stable \emph{map}. The second is the base change of the
smooth forgetful map on the locus where the extended domain
is stable as a curve, by the vanishing of $H^1$ for the
pullback of $T_G$.

Use a coordinate $z$ on the stabilized marked line,
finite near the attaching point. Let $z_i$ be the positions of
the auxiliary marks after contraction. If $n_{\mathrm{tail}}=1$, place the
original mark on the tail at $z=0$ on the stabilized line.
The coordinate on $D_1$ is $z_1$, with boundary
$z_1=0$. If $n_{\mathrm{tail}}=0$, the coordinates on $D_2$
near this divisor are $(z_1,z_2-z_1)$, with boundary
$z_2-z_1=0$. In the latter case both positions are away from
the original marks. Indeed an inverse to the position map
near the diagonal is obtained by blowing up the family of
lines at $(z-z_1,z_2-z_1)$ and taking the strict transforms
of the sections. The two colliding sections meet the new
component at $0,1$ and its node is at infinity. This is the
stabilization construction for an extra section
\cite{qpCurves}; for $n_{\mathrm{tail}}=1$ use the ideal
$(z,z_1)$ instead.

Let $\tau$ be a uniformizer on the transverse DVR in the original
map chart. Near our point both $p_+$ and $q_+$ preserve the
underlying nodal curve. The pullbacks of the two boundary
divisors therefore have the same support, and both are reduced
by smoothness. In particular $z_1$ in the marked case and
$z_2-z_1$ in the unmarked case are unit multiples of $p_+^*\tau$
after restriction to this DVR. Lifting the auxiliary marks,
after an \'etale extension if necessary, gives the blowup of
the stabilized line at $(z-z_0,\tau)$. Here $z_0=0$ in the
marked case; in the unmarked case any lift of the attaching
point on the original DVR gives the same ideal, since two lifts
differ by a multiple of $\tau$. Thus the blowup coordinates can
be chosen independently of the moving marks. We work throughout
on smooth charts of the stacks, not on a ramified coarse space.

\smallskip\noindent\emph{Graded lines.}
Write $E_0$ for the exceptional curve, of self-intersection
$-1$. The variable
graded line $B_i$ differs from the pullback of $\OO(a_i)$
by the twist $-b_i E_0$, up to a base line: restrict to the
tail to determine the coefficient, using that the total special
fiber is principal. The fixed lines are pulled
back. Base twists cancel by the equal Euler exponents on the
two sides of \eqref{eq:j}, and the marked graded fibers cancel
as actual lines even at a mark on the tail.

For a pulled-back line twisted by $lE_0$ the reference frame of
$\lambda$ has order $-\binom l2$. Indeed the change from $l-1$
to $l$ is the determinant of cohomology of a line of degree
$-l$ on $E_0$. Its contribution to the order is $1-l$: a
length-one torsion module in degree zero contributes $+1$,
by its resolution by multiplication by $\tau$. Starting with
order zero at $l=0$, the same difference formula works backwards
for negative $l$. For $i<j$ the twists
in the fixed-target, fixed-source and self-comparisons are
$b_i,-b_j,b_i-b_j$, respectively. Thus the contribution of the
inverse determinants to $\ord\Phi$ is
\[
 \sum_{i<j}\left\{\binom{b_i-b_j}{2}
                -\binom{b_i}{2}-\binom{-b_j}{2}\right\}
         =-\sum_{i<j}b_i b_j=Q(d').
\]

\smallskip\noindent\emph{Domain.}
Let $\mathcal E$ on $\mathfrak M$ have fiber $H^0(A^*T_G)$
for the variable stable map $A$. This is the bundle in the
self-comparison. On the above neighborhood there are exact
tangent sequences
\[
\begin{array}{ccccccccc}
0&\to&T_{p_+}&\to&T_{\mathfrak M^+}&\xrightarrow{dp_+}&
                  p_+^*T_{\mathfrak M}&\to&0,\\
0&\to&p_+^*\mathcal E&\to&T_{\mathfrak M^+}&\xrightarrow{dq_+}&
                  q_+^*T_{D_{n_+}}&\to&0 .
\end{array}
\]
Put $\alpha=dp_+|_{p_+^*\mathcal E}$ and
$\beta=dq_+|_{T_{p_+}}$. Consider the sum of the two kernel
inclusions $T_{p_+}\oplus p_+^*\mathcal E\to T_{\mathfrak M^+}$.
Splitting the first sequence locally gives its matrix on the
left below, and splitting the second gives the one on the right
after interchanging the two summands:
\[
 \begin{pmatrix}\one_{n_+}&*\\0&\alpha\end{pmatrix},
 \qquad
 \begin{pmatrix}\one_s&*\\0&\beta\end{pmatrix}.
\]
All basis changes are invertible over the DVR, so
$\ord\det\alpha=\ord\det\beta$.

On a smooth domain $\alpha$ is the identification of sections
of the pulled-back tangent bundle with motions of a map on
the fixed marked line. The arrow needed for \eqref{eq:j}
is from $\det(\mathcal E)^{-1}$ to $\omega_{\mathfrak M}$.
It is therefore induced by $(\alpha^{-1})^\vee$, not by
$\alpha^\vee$. Its order is $-\ord\det\beta$.

To compute $\beta$, vary the extra marks with the original
stable map fixed. Locally the choices of marks form the open
set of distinct points in the $n_+$-fold fiber product of the
smooth locus of the curve, away from the original sections.
Thus in the blowup charts $z_i=z_0+\tau v_i$ the differentials
$d_{p_+}v_i$ form a relative basis, even on the special fiber.
Since $z_0$ and $\tau$ come from the original DVR,
$d_{p_+}z_i=\tau\,d_{p_+}v_i$. In the
pointed-curve coordinates above the matrices of $\beta$ are,
up to invertible changes of bases,
\[
       n_{\mathrm{tail}}=1:\quad(\tau),\qquad
       n_{\mathrm{tail}}=0:\quad
       \begin{pmatrix}\tau&0\\-\tau&\tau\end{pmatrix}.
\]
In particular the determinant vanishes to order \emph{exactly}
$n_+$; there is no further dependence between the directions.
Since $p_+$ is smooth the order descends unchanged. Adding
the domain term $-n_+$ to $Q(d')$ proves \eqref{eq:pole}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:boundary}]
By Lemma~\ref{lem:pole} the only possible pole is simple,
on an unmarked tail with $Q(d')=1$, equivalently with $d'$
a single interval of ones. On \emph{every} unmarked tail the
two mixed bundles $\VV_{xt},\VV_{tz}$ have respective degrees
$-\sum_{i<j}b_i$ and $\sum_{i<j}b_j$, both equal to $|d'|$.
By Riemann--Roch each has at least $|d'|$ sections vanishing
at the node. Extend them by zero to the other component.
All marked evaluations vanish. A square matrix over a DVR with
corank at least $l$ on the special fiber has determinant
divisible by the $l$th power of a uniformizer, by elimination
using an invertible minor. This proves the asserted vanishing
along $U$. In particular a single determinant supplies the
factor needed to cancel the possible pole. The flag estimate
and regularity in codimension one give both injections in
\eqref{eq:inclusions}.
\end{proof}

\begin{example}[The pole occurs]
Take $G=\PP^1$, degree one, with three point conditions. At a
general unmarked tail the main component is constant. In either
mixed problem the line on the family is the pullback of
$\OO(2)$ twisted by $-E_0$, up to base lines. Its sections form
a colength-one sublattice of the three quadratic sections, by
vanishing at the blowup center. Evaluation of the original
quadratics at the three marks is an isomorphism, so both mixed
determinants vanish to order exactly one. Formula~\eqref{eq:pole}
gives $-1$. One cannot discard the correction by assuming that
the line identification itself extends.
\end{example}

\begin{example}[A direct calculation with $Q(d')=2$]\label{ex:twotails}
In $\Fl_4$ take $d=d'=(1,0,1)$, for instance with
$u=v=2143$ and $w=1234$. Here $b=(-1,1,-1,1)$.
We compute the two orders without the auxiliary-mark argument.
The middle plane $W$ is constant. For fixed $W$ and a splitting
$V=W\oplus W'$ the map is a pair of maps to
$\PP(W)\times\PP(W')$, each of degree one. Locally vary $W$
in a Grassmannian chart and keep a splitting. Take the pair
\[
   (\phi,g\circ\phi),\qquad
   \phi(z)=\eta+\frac{\tau}{z-p},\qquad g\in\mathrm{PGL}_2 .
\]
Blow up the ideal $(z-p,\tau)$ to extend the pair. On the tail
the first map is $\eta+1/v$ in $v=(z-p)/\tau$. For an unmarked
tail vary $p$ away from the marks; for a marked tail put $p=e+\tau\zeta$ with
the mark $e$ finite. These give local parameters at a general
point of the divisor: on the boundary the first projection
identifies the tail with its target, $\eta$ records the node,
and $g$ records the second projection. The remaining parameter
is the attachment $p$ on the main component or the position
$v=-\zeta$ of the mark on the tail. The node has smoothing
parameter $\tau$. The outside flags vary in smooth cell factors.

In the two-plane splitting the mixed quotient is a direct sum
of the four constant directions $\Hom(W,W')$ and the two
line comparisons, one in each plane. Take fixed maps with
the same middle plane. Each line comparison is the pullback
of $\OO(2)$ twisted by $-E_0$ in the mixed case and by $-2E_0$
in the self-comparison. Indeed the moving degree-one pencil
has one base point before the blowup. In the ordinary quadratic
basis $1,w,w^2$, $w=z-p$, the two lattices of sections have
bases
\[
             (\tau,w,w^2),\qquad (\tau^2,\tau w,w^2)
\]
by membership in $(w,\tau)$ and $(w,\tau)^2$. The two mixed
determinants of sections thus each have colength $2$, and the
self-comparison has colength $6$. The contribution of their
inverse determinants is $6-2-2=2$.

For the domain term compute the differential from the map
parameters to sections on the smooth fiber. In the first
projection, multiplying infinitesimal changes of $\phi$ by
$w^2$ gives $w^2,w,\tau$ for $\eta,\tau,p$. In the second,
after transporting by $g^{-1}$, varying $g$ gives
$w^2,w(\eta w+\tau),(\eta w+\tau)^2$. These two diagonal
blocks have determinant orders $1,3$ in ordinary quadratic
bases. Varying $W$ gives an invertible block in $\Hom(W,W')$.
Replacing $p$ by $e+\tau\zeta$ costs one further factor of
$\tau$ in the marked case. Passing to the self-comparison
lattice therefore gives order
$1+3+n_{\mathrm{tail}}-6=n_{\mathrm{tail}}-2$. Altogether
$\Phi$ has order $0$ for the unmarked tail and $1$ for the
marked tail, as predicted by \eqref{eq:pole}.
\end{example}

\section{Interpolation on one fiber}\label{sec:upper}
We now apply point transfer. The application needs regularity
of $\Phi D(-,z)$, not just regularity of $\Phi D(x,-)D(-,z)$.

\begin{theorem}[Evaluation and interpolation]\label{th:interp}
In characteristic zero let $T$ be the fiber of $\pi:S\to B$
over a general tuple of outside flags, with the empty fiber
allowed. Restriction to $T$ is an isomorphism on global sections
of each of
\[
        L(-U),\quad R(-U),\quad
        \omega_\pi\otimes R^{-1},\quad \omega_\pi\otimes L^{-1}.
\]
More explicitly, for $T=\{t_1,\ldots,t_c\}$ the mixed kernel
satisfies
\[
 \boxed{\displaystyle D(x,z)=\sum_{i=1}^{c}
               \frac{D(x,t_i)D(t_i,z)}{D(t_i,t_i)}.}
\]
The identity is in $L(x)\otimes R(z)$, and the displayed
separated expression has minimal length $c$.
\end{theorem}
\begin{proof}
Put $\mathcal H=\omega_\pi\otimes R^{-1}$. If
$\gamma\in H^0(S,\mathcal H)$ vanishes on $T$, then for every
$x\in S^\circ$ the constant $T_{\OO_B}(D(x,-)\gamma)$
is zero, by evaluating it over $T$. We use a frame of the
fixed line $L(x)$. For an empty general fiber the trace is
already zero. By Lemma~\ref{lem:extend-test}, the map $\nu$
of \eqref{eq:test} satisfies the hypotheses of
Lemma~\ref{lem:transfer} with determinant $D(x,-)$ up to a
nonzero constant. Therefore $\gamma(x)=0$ for every $x$ in
the open. This proves injectivity for $\mathcal H$, and hence
for $L(-U)$ by \eqref{eq:inclusions}. The reversed comparison
gives the other two injections. If $T$ is empty, all four
spaces of sections vanish and $D$ is identically zero.

Otherwise $T$ consists of $c$ reduced points of $S^\circ$ in the
\'etale locus. By Lemma~\ref{lem:lines}, $D(t_i,t_j)$ is zero for
$i\ne j$ and nonzero for $i=j$. Thus $D(-,t_i)$ give a diagonal
basis on $T$. They are sections of $L(-U)$ by
Proposition~\ref{prop:boundary}, after framing the fixed factors.
This proves surjectivity for $L(-U)$ and $\mathcal H$; reverse
the comparison for the other two lines.

For fixed $z$ the two sides of the displayed identity agree
on $T$ and belong to the same section space in the first variable.
Injectivity proves the identity, including its normalization.
Evaluation on $T\times T$ shows that fewer than $c$ separated
terms cannot suffice.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{th:main} and~\ref{th:many}]
Propositions~\ref{prop:degree} and~\ref{prop:graph} and
Theorem~\ref{th:interp} give $\rk M=\coef$ in characteristic
zero. Regard the finite positions after $0,1$ as indeterminates.
The entries of $M$ are polynomials in those positions over
$\ZZ$, using the same monomial indices before and after
specialization and allowing zero rows and columns. Every minor
of size $c+1$ vanishes for distinct positions over $\mathbb C$,
hence is the zero polynomial over $\ZZ$. Thus the upper bound
survives \emph{every} specialization. Proposition~\ref{prop:lower}
gives the reverse bound whenever the marks remain distinct.
This proves Theorem~\ref{th:many} and the word tests in
Section~\ref{sec:rule}. For two factors there are no position
variables. No prime divides a nonzero Smith invariant of the
integer matrix, since otherwise its rank would drop modulo
that prime. This gives Theorem~\ref{th:main}.
\end{proof}

\begin{corollary}[Integral constant rank]\label{cor:universal}
Let $\Delta=\prod_{0\le i<j<r}(\zeta_j-\zeta_i)$, with
$\zeta_0=0,\ \zeta_1=1$. Over
$\ZZ[\zeta_2,\ldots,\zeta_{r-1},\Delta^{-1}]$ the image of
the word matrix is locally a direct summand of rank $c$.
Equivalently, in the polynomial ring its $c$-rowed minors
generate an ideal containing a power of $\Delta$.
\end{corollary}
\begin{proof}
The $c$-rowed minors generate the unit ideal after localization,
since otherwise a residue field would contradict
Theorem~\ref{th:many}. Where one such minor is invertible,
elimination splits off an identity block. All remaining entries
are zero by vanishing of the larger minors.
\end{proof}

Collisions really can matter. For $n=2$ and $2h$ copies of $21$
take $w=12$ and $d_1=h$. The internal rows identify the plus
coefficients at levels $j$ with the minus coefficients at levels
$2h-j$. The marked rows thus evaluate a polynomial of degree
at most $2h$ at the $2h$ finite marks and take its top coefficient
at infinity. The determinant is $\pm\Delta$ and the word matrix
has just one entry.

\begin{example}[Empty general fiber, nonempty incidence]
For $u=v=312$, $w=123$, $d=(1,1)$ the two finite marks prescribe
the lines of the flags, and infinity prescribes the entire flag.
The three prescribed projective points must be collinear since
the line projection has degree one. Over a general collinear
triple choose coordinates so that the line map is $[1:z:0]$.
The plane can have normal $(-z,1,\alpha+\beta z)$: it annihilates
the line, and a general prescribed plane at infinity fixes $\beta$
but leaves $\alpha$ free subject to open conditions. Thus there
are positive-dimensional fibers even though the general fiber
is empty. Theorem~\ref{th:interp} forces the entire comparison
kernel to vanish. In fact, since $c=0$, every nonempty fiber of
$\pi:S^\circ\to B$ has positive dimension by
Theorem~\ref{th:artin}(2) below.
\end{example}

\subsection{The determinant and the trace pairing}
An invertible matrix of values of a determinant section can
give a pair of bases, as in the frame argument in strange
duality \cite[\S2]{qpDuality}. Here the inverse map has its
own geometric description. Set
\[
       V_L=H^0(S,L(-U)),\qquad V_R=H^0(S,R(-U)).
\]
Fix the constant line factors as in \eqref{eq:j}, with the sign
such that $\Phi(D(t,t))=\det d\pi_t$ on the open.

\begin{corollary}[Trace duality]\label{cor:push}
In characteristic zero the pairing
\[
    V_L\times V_R\longrightarrow k,\qquad
    (f,g)\longmapsto T_{\OO_B}(\Phi(fg))
\]
is perfect, with inverse tensor $D\in V_L\otimes V_R$.
Evaluation and \eqref{eq:inclusions} give isomorphisms
over the entire base:
\begin{align*}
 V_L\otimes\OO_B&\xrightarrow{\ \sim\ }\pi_*L(-U)
                   \xrightarrow{\ \sim\ }\pi_*(\omega_\pi\otimes R^{-1}),\\
 V_R\otimes\OO_B&\xrightarrow{\ \sim\ }\pi_*R(-U)
                   \xrightarrow{\ \sim\ }\pi_*(\omega_\pi\otimes L^{-1}).
\end{align*}
Thus the two corrected direct images are mutually dual constant
bundles of rank $c$. No choice of a fiber or a basis enters these maps.
\end{corollary}
\begin{proof}
The product in the trace is regular by \eqref{eq:inclusions}.
At a general fiber as in Theorem~\ref{th:interp} the pairing is
\[
             \langle f,g\rangle
                 =\sum_i\frac{f(t_i)g(t_i)}{D(t_i,t_i)}.
\]
Indeed in parameters pulled back from $B$ at an \'etale point
the relative canonical frame is $\det d\pi$ and the local trace
in this frame is the identity: the point Koszul generator in
Section~\ref{sec:transfer} pulls back to the same generator.
The trace is constant since $B$ is proper and connected.
The restriction isomorphisms and the diagonal entries
$D(t_i,t_i)$ now give perfectness. Formula~\eqref{eq:intro-interp}
extends $D$ to the external product of the two corrected lines
and identifies it with the inverse tensor. Equivalently, in
any pair of trace-dual bases $f_i,g_i$ one has
$D(x,z)=\sum_i f_i(x)g_i(z)$. These statements include the
zero spaces when $c=0$.

Put $\mathcal H=\omega_\pi\otimes R^{-1}$. For any line bundle
$\mathcal N$ on $B$ the map
\[
 H^0(S,\mathcal H\otimes\pi^*\mathcal N)
 \longrightarrow\Hom_k(V_R,H^0(B,\mathcal N)),\qquad
 \gamma\longmapsto\big[g\mapsto T_{\mathcal N}(g\gamma)\big]
\]
is injective. In fact, test against $g=D(x,-)$ for each
$x\in S^\circ$, framing $L(x)$. Lemmas~\ref{lem:extend-test}
and~\ref{lem:transfer} imply that an element in the kernel
vanishes at every such $x$. In the other direction
$f\otimes h\mapsto\Phi(f)\pi^*h$, using the first inclusion in
\eqref{eq:inclusions}, maps $V_L\otimes H^0(B,\mathcal N)$
into the source. The composite is the perfect pairing tensored
with $H^0(B,\mathcal N)$, by compatibility of \eqref{eq:trace}
with multiplication by $h$ (dually, pullback commutes with
multiplication). Thus both maps are isomorphisms.

The inclusion of $L(-U)$ in $\mathcal H$ is injective,
so evaluation into $L(-U)$ and that inclusion separately give
isomorphisms on sections after twisting by $\pi^*\mathcal N$.
The projection formula, Serre vanishing and generation for
large ample twists give the first row of sheaf isomorphisms.
Reverse the comparison for the second.
\end{proof}
The assertion concerns ordinary direct images. It does not
require cohomology and base change at positive-dimensional
fibers or assert vanishing of higher direct images.

\subsection{Interpolation with multiplicities}\label{sec:artin}
Return to an algebraically closed field $k$ of arbitrary
characteristic and fix the smooth marked line. We distinguish
the pairing on a finite fiber from interpolation of the kernel
on all of $S^\circ\times S^\circ$. Only the lines on $S^\circ$
are used; no resolution in positive characteristic is needed.

\begin{theorem}[Pairing and interpolation]\label{th:artin}
Let $T$ be any nonempty finite scheme-theoretic fiber of
$\pi:S^\circ\to B$. Write $A=H^0(T,\OO_T)$,
$L_T=H^0(T,L|_T)$ and $R_T=H^0(T,R|_T)$, and let
$c=\coef$.
\begin{enumerate}
\item The restriction $D_T$ to $T\times T$ gives an $A$-linear
isomorphism by contraction
\[
        R_T^*=\Hom_k(R_T,k)\ \xrightarrow{\ \sim\ }\ L_T
        ,\qquad \varphi\longmapsto(1\otimes\varphi)D_T .
\]
The inverse pairing is induced by a unique
$k$-linear functional $\theta_T:L_T\otimes_A R_T\to k$.
\item The length of $T$ is at most $c$. In particular, if $c=0$,
there is no nonempty finite fiber of $\pi:S^\circ\to B$. The identity
\[
           D(x,z)=\theta_T\big(D(-,z)|_T\otimes_A D(x,-)|_T\big),
\]
where $\theta_T$ acts only on the middle factors, holds for all
$x,z\in S^\circ$ if and only if $\dim_k A=c$. In particular
it holds over the open $W$ of Proposition~\ref{prop:degree}.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) Give $R_T^*$ the action $(a\varphi)(v)=\varphi(av)$.
On $T\times T$ the class of the identity is killed by
$A_{xy}$ since the outside flags agree. Its entries cut out
the diagonal scheme-theoretically: over any test scheme,
vanishing says that the identity respects the two universal
flags of subbundles. They then coincide by fiberwise equality
of ranks and Nakayama's lemma. The adjugate therefore gives
$(a\otimes1-1\otimes a)D_T=0$ for all $a\in A$. This is
precisely $A$-linearity of the contraction map.

For each closed $x\in T$ the argument in
Proposition~\ref{prop:lower} applies in the regular local ring
of $S^\circ$ at $x$: the fiber is finite there, so $\nu\rho$
is a system of parameters. Thus $D(x,-)$ is nonzero on the
local scheme $T_x$, even if its value at the reduced point
vanishes. Some $k$-linear functional on $R_T$ therefore gives a
nonzero contraction in the one-dimensional fiber of $L_T$ at
$x$. Nakayama's lemma gives surjectivity. Both vector spaces
have dimension $\dim_k A$ since $L_T$ and $R_T$ are invertible
$A$-modules. The inverse is $A$-linear, so its pairing is
balanced and gives $\theta_T$.

(2) By Theorem~\ref{th:many} and Proposition~\ref{prop:graph}
the kernel has separation rank $c$. If $c=0$, then $D$ vanishes
on a dense open and hence as a section on the reduced product
$S^\circ\times S^\circ$. Its restriction to $T\times T$ would
therefore be zero even for nonreduced $T$, contradicting (1)
for any nonempty finite fiber.

Now suppose $c>0$. Choose a minimal expression as a sum of separated sections on
$S^\circ$: an invertible evaluation minor and its bordered
minors give such an expression using slices of $D$ itself.
The identity holds everywhere since it holds on a dense open
of the smooth product. Restricting the sections to $T$ cannot
increase tensor rank. By (1) the restricted rank is $\dim_k A$,
so $\dim_k A\le c$. If equality holds, the two lists of
restricted sections are bases dual under $\theta_T$. Contracting
in these bases gives the displayed identity. Conversely, its
right side has separation rank at most $\dim_k A$, as one sees
by expanding in any two dual bases. Thus interpolation forces
equality. Over $W$ the length is $c$ by flatness.
\end{proof}

For a reduced fiber, the inverse pairing is exactly division
by $D(t_i,t_i)$ followed by summation. For a nonreduced fiber
the ordinary trace of multiplication would kill nilpotents;
the functional above is specified by the comparison tensor.

\subsection{Isolated solutions and moving solutions}
Let $P_L,P_R$ be the spans of the slices $D(-,z)$ and $D(x,-)$
on $S^\circ$, respectively, allowing frames at the fixed points.
Over any algebraically closed field these spaces have dimension
$c$, and $D\in P_L\otimes P_R$ pairs $P_L^*$ with $P_R^*$
perfectly. This follows from the evaluation-minor argument
in Theorem~\ref{th:artin}. In characteristic zero they are the
restrictions of $V_L,V_R$. In every characteristic, over the
finite flat open $W$ for the fixed marks, evaluation identifies
$P_L\otimes\OO_W$ with the direct image of $L$, and likewise
on the right: these are maps of rank-$c$ bundles and
Theorem~\ref{th:artin} gives isomorphisms on each fiber.

\begin{corollary}[Excess fibers]\label{cor:excess}
In any fiber of $S^\circ\to B$ let $T$ be the union of its
isolated points with their full local schemes, and $Z$ the
reduced union of its positive-dimensional components. Let
$r_L(Z),r_R(Z)$ be the ranks of restriction of $P_L,P_R$
to $Z$. Then
\[
               \operatorname{length}T+r_L(Z)+r_R(Z)\le c.
\]
In particular, if the isolated solutions account for $c-1$
units of length, then either $D(x,-)$ vanishes identically
for every $x\in Z$ or $D(-,x)$ does so for every $x\in Z$.
\end{corollary}
\begin{proof}
The proof of Theorem~\ref{th:artin}(1) is local at each isolated
point and applies unchanged to $T$: the parameter condition
was needed only there. Thus the images in $P_L^*,P_R^*$ of
the duals of restriction to $T$ pair perfectly and have
dimension $\operatorname{length}T$. On the product of the
fiber with itself, $D$ is supported on the diagonal by the
same adjugate argument. Hence it vanishes on $T\times Z$
and $Z\times T$, including the nilpotents of $T$. It vanishes
also on $Z\times Z$, which is reduced with dense off-diagonal
locus. The two evaluation spans at points of $Z$ therefore
lie in the complementary paired spaces of dimension
$c-\operatorname{length}T$ and annihilate one another.
Their dimensions are $r_L(Z),r_R(Z)$ since $Z$ is reduced.
\end{proof}

\begin{example}[Equality with a moving family]\label{ex:ruling}
Take four copies of $1324$, $w=3412$ and $d=0$. This is the
problem of lines meeting four lines in $\PP^3$; the coefficient
is two by Pieri on $\Gr(2,4)$. For $V=U_1\otimes U_2$ with
$\dim U_i=2$, take the four outside two-planes to be
$\ell_e\otimes U_2$ for distinct lines $\ell_e\subset U_1$.
The planes $P=U_1\otimes b$, $b\in\PP(U_2)$, meet all four.
For general refinements and a general flag at infinity, a
dense open of this family lies in the incidence: the position
at infinity requires $P$ complementary to $\F_{\infty,2}$
and completes it by $P\cap\F_{\infty,3}$ and $P+\F_{\infty,1}$.
For any one such $P$ the four one-dimensional intersections
give the open positions for general refinements and completion.

Both restriction ranks are positive. Indeed the two rows at
infinity remove the intervals $12,34$ in adapted bases,
leaving $\Hom(P_y,V/P_x)$. At mark $e$ the remaining row is
$H\mapsto\lambda_e^x(Hv_e^y)$, where $v_e^y$ spans
$P_y\cap\F^y_{e,2}$ and $\lambda_e^x$ annihilates the image of
$\F^x_{e,2}$ in $V/P_x$. On the family the four vector lines
are pairwise distinct, as are the four covector lines. Fixing
the vectors, choose the covectors in the other argument in
two equal pairs with independent representatives. The four
rows are then independent. Such choices are available by varying
the outside flags: in a basis adapted to the map flag the
intersecting line can be any line of $P$ other than the first
step, and the projected line any line of $V/P$ other than the
image of the third step. Interchanging the roles gives the
other nonzero slice. Thus $r_L(Z)=r_R(Z)=1$ and $T$ is empty.
\end{example}

\section{Multiplicity from thin interval diagrams}\label{sec:thin}
We now use the two alphabets to compute multiplicities, not
just to test vanishing. For each interval $\alpha=ij$ put
\begin{equation}\label{eq:imbalance}
 m_{ij}=\#\{e\in J_r:ij\in\inv(\sigma_e)\},\qquad
 \delta_{ij}=1+a_j-a_i-m_{ij}.
\end{equation}
Thus $\delta_{ij}$ is the excess of columns over \emph{all}
rows at $ij$, including the marks. For a set $J$ of intervals
write $\delta(J)=\sum_{\alpha\in J}\delta_\alpha$.
Call $J$ an ideal if it is closed under subintervals. Assume
\eqref{eq:size}, so the total excess is zero. If $\delta(J)>0$
for any ideal the coefficient is zero by \eqref{eq:hall};
henceforth suppose all these sums are nonpositive. An ideal is
\emph{tight} if $\delta(J)=0$. At degree zero these cuts are
the complements of the equal-size cuts in Purbhoo's root game
\cite[\S3.2.3 of the arXiv version]{qpPurbhoo}.

Take any chain of tight ideals from the empty set to the full
set. Call the successive differences \emph{blocks}. A block
is \emph{thin} if no interval in it contains another interval
of the block with \emph{both} endpoints changed. Thus every
strict containment in a thin block has one of the forms
\[
              ij\ \longrightarrow\ iq\quad(X),\qquad
              ij\ \longrightarrow\ pj\quad(Y).
\]
The colors indicate the only possible letters on these edges.
For example the entire interval diagram in rank three is thin:
\[
        12\ \xleftarrow{\ X\ }\ 13\ \xrightarrow{\ Y\ }\ 23 .
\]

In each block send $\delta_\alpha$ units from each interval
with $\delta_\alpha>0$ to strictly contained intervals, giving
each interval with $\delta_\beta<0$ exactly $-\delta_\beta$
units. We call this an \emph{allocation}. For a thin block,
let $x_\alpha,y_\alpha$ count units of the two colors incident
to $\alpha$, counting at both ends of each transfer. Call
$\alpha$ \emph{mixed} if $x_\alpha y_\alpha>0$.

\begin{theorem}[Thin blocks]\label{th:thin}
Allocations exist, and in a thin block the numbers
$x_\alpha,y_\alpha$ do not depend on the allocation.
If all blocks are thin, then
\begin{equation}\label{eq:thin}
       1\le \coef\le\prod_{\alpha}
                          \binom{x_\alpha+y_\alpha}{x_\alpha},
       \qquad
       \coef=1\quad\Longleftrightarrow\quad
                        \text{no interval is mixed}.
\end{equation}
Equality in the upper bound holds under the following two
conditions:
\begin{enumerate}
\item Some allocation has no transfer with two mixed ends.
\item Distinct blocks containing mixed intervals use disjoint
sets of letters in their diagonal submatrices.
\end{enumerate}
In particular the formula is exact if there is just one mixed
interval, regardless of letters shared with the other blocks.
\end{theorem}

For example, if $\delta$ vanishes identically we get one.
At $d=0$ this says that a partition of the positive roots
by the inversion sets of the insertions has intersection
number one, the full-flag case of classical multiplicity one
for the Belkale--Kumar product
\cite{qpRichmond,qpFranconeRessayre}; compare also
\cite{qpDimitrovRoth}. Positive degrees permit
both repeated and missing inversions even in this special case.

\subsection{Allocations and cuts}
To find an allocation, place a directed edge from each interval
to each interval obtained by shortening it by one at one end.
Feed positive excesses from a source and drain deficits to a
sink, with the prescribed amounts as capacities. Give the
shortenings capacity one more than the total supply $s_+$.
A cut of capacity at most $s_+$ must have an ideal $J$ on
the source side, and its capacity is $s_+-\delta(J)$. Hence
an integral maximum flow sends all $s_+$ units. Decompose it
into unit paths. No path can enter and then leave a tight ideal,
and its balance precludes any inflow. Taking just the endpoints
of the paths therefore gives allocations within the blocks.

This also gives a polynomial-time way to find a finest chain
without enumerating ideals. In the residual graph of a maximum
flow, every shortening remains and a used shortening has its
reverse as well. A tight ideal is precisely an interval set
closed under these residual edges: a minimum cut has no
outgoing residual edge, and the edges at source and sink are
saturated. Add the strongly connected components in reverse
topological order. This gives a maximal chain and no tight
ideal can split any of its blocks. Integrality and the time
bound here also follow by augmenting one unit at a time,
since $s_+$ is polynomially bounded after \eqref{eq:size}.

A difference of ideals is order-convex: it contains every
interval between two comparable members. In a thin block
the undirected graph of unit shortenings is a union of paths.
Indeed, orient each edge temporarily by increasing the varying
coordinate in $(i,j)$. Two outgoing neighbors would be
$(i+1,j)$ and $(i,j+1)$, forbidden by thinness; the same
holds for two incoming neighbors. There are no directed cycles.
Now route each allocated unit along the unique intervening
segment, restoring the shortening directions. Cutting a path
at an edge determines the flow across it by the sum of
$\delta$ on one side. Where the path changes color both
shortenings point in or both point out. All flow there starts
or ends there, so the two color counts are forced. Elsewhere
there is only one possible color. This proves the first
assertions of Theorem~\ref{th:thin}.
Condition (1) can now be tested by a second flow, directly
from positive to negative intervals in each block, omitting
arrows with two mixed ends. Thus when the product formula
applies to the finest blocks, it gives a deterministic
polynomial-time calculation even for exponentially large answers.

\subsection{The maps between two intervals}
Work over an algebraically closed field with distinct marks.
The next calculation is what makes the cut inequalities
sufficient in the thin case. For $\alpha=ij$ put
\[
 g_\alpha=a_j-a_i,\qquad
 Z_\alpha=\sum_{e:\,\alpha\in\inv(\sigma_e)}[\zeta_e],\qquad
 M_\alpha=\OO_{\PP^1}(g_\alpha)(-Z_\alpha).
\]
The degree of $M_\alpha$ is $\delta_\alpha-1$. The diagonal
part of the graph at $\alpha$ is the two-term complex for
$M_\alpha$: take the truncated \v Cech map of
Proposition~\ref{prop:graph} for $\OO(g_\alpha)$ and append
the evaluations at $Z_\alpha$. This computes the kernel
sheaf of restriction to $Z_\alpha$, by the evaluation exact
sequence. In particular its kernel and cokernel are
$H^0(M_\alpha)$ and $H^1(M_\alpha)$.

\begin{lemma}[Independent two-interval maps]\label{lem:hankel}
In the diagonal submatrix of a thin block, eliminate the
constant pivots of the individual intervals. Up to a nonzero
constant its determinant becomes the determinant of a map
\begin{equation}\label{eq:residual}
     \bigoplus_{\delta_\alpha>0} H^0(M_\alpha)
            \longrightarrow
     \bigoplus_{\delta_\beta<0} H^1(M_\beta).
\end{equation}
The entry from $\alpha$ to $\beta$ is zero unless
$\beta\subsetneq\alpha$, and uses only the color of that
containment. Set all letters of strict containments other than
positive-to-negative ones to zero within this block. For each
remaining pair the possible maps are exactly
\begin{equation}\label{eq:hankel}
        (f,h)\longmapsto \lambda_{\beta\alpha}(fh),\qquad
        h\in H^0(\omega_{\PP^1}\otimes M_\beta^{-1}),
\end{equation}
where $f\in H^0(M_\alpha)$ and $\lambda_{\beta\alpha}$ ranges
independently over the dual of
$H^0(\omega_{\PP^1}\otimes M_\alpha\otimes M_\beta^{-1})$.
Here we use Serre duality on the target of \eqref{eq:residual}.
\end{lemma}
\begin{proof}
Order intervals by inclusion. Elimination of the diagonal
isomorphism parts only adds terms along chains of strict
containments: the pivot block is triangular with constant
invertible diagonal. A chain in a thin block keeps one endpoint
fixed, giving the color assertion. Moreover a letter is used
for at most one strict containment in this block. For example,
two occurrences of the pair of indices $q,j$ for an $X$-letter
at distinct left endpoints $i<i'$ would put both $ij$ and
$i'q$ in the block. The argument for $Y$ is the reverse.
After the indicated specialization no two remaining strict
containments compose. The residual map for a pair is therefore
just its original off-diagonal map restricted to the diagonal
kernel and projected to the diagonal cokernel.

Consider this pair alone, ordered $\beta,\alpha$. Before the
marked conditions, its transition is
\[
        \begin{pmatrix}z^{g_\beta}&u(z)\\0&z^{g_\alpha}\end{pmatrix},
       \qquad u(z)=\sum_{g_\beta<t<g_\alpha}u_tz^t
\]
with arbitrary coefficients. Indeed for $ij\to iq$ divide
\eqref{eq:cech} by $z^{a_i}$ to obtain
$u=\sum_t X_{qj,t}z^{t-a_i}$. For $ij\to pj$ substitute
$P_{ji}=z^{a_j-a_i}Q_{ji}$ in the other equation to obtain
$u=-\sum_tY_{ip,t}z^{t+a_j-a_i-a_p}$. In each case the
indicated powers give the full range. The conditions at a
mark are vanishing of the $\alpha$ coordinate if marked
there, and vanishing of the $\beta$ coordinate plus an arbitrary
multiple of the $\alpha$ coordinate if $\beta$ is marked there.
Thus the modified bundle is an extension
\begin{equation}\label{eq:marked-extension}
        0\longrightarrow M_\beta\longrightarrow E
                       \longrightarrow M_\alpha\longrightarrow0.
\end{equation}
The map of kernel to cokernel is its connecting map, up to
sign: lifting a section in the two chart terms and taking its
gluing and evaluation errors is the connecting construction.
The finite truncation gives this same map since the discarded
tails are acyclic on both graded terms.

Conversely, start with any extension \eqref{eq:marked-extension}.
Split it locally at each mark. In these split frames enlarge
each of the two line lattices by a simple pole if that line
was marked there. The result is an extension of
$\OO(g_\alpha)$ by $\OO(g_\beta)$. The original lattice is
recovered by exactly the stated vanishing conditions: changing
a lift of the quotient frame adds a multiple of the subline
frame. Normalize the transition of the enlarged bundle by
the two chart changes of \eqref{eq:transition}, keeping the
graded frames fixed. This gives the displayed $u$ and allowed
marked letters, including at infinity. All extension classes
are thus realized. The connecting map is cup product with
the class in $H^1(M_\beta\otimes M_\alpha^{-1})$, giving
\eqref{eq:hankel} by Serre duality. The disjointness of letters
for different pairs in the block proves independence.
\end{proof}

\subsection{The rank of a thin block}
\begin{proof}[Proof of Theorem~\ref{th:thin}, continued]
Write $D_C$ for the determinant of a block $C$ and $r_C$ for
its separation rank. The two spaces at a positive and a
negative interval in \eqref{eq:residual} have dimensions
$\delta_\alpha$ and $-\delta_\beta$, respectively. Each
nonzero term of this determinant specifies an allocation.
At each interval choose which $x_\alpha$ of its $|\delta_\alpha|$
basis indices use the color $X$. Group terms by these choices.
For fixed choices the sum is, up to sign, the product of
the determinant on the chosen indices using only $X$ entries
and the one on the remaining indices using only $Y$ entries.
This proves the binomial upper bound for $r_C$.

For the converse test, fix an allocation. Give each unit
from $\alpha$ to $\beta$ a point of the affine line, away from
the marks, and take $\lambda_{\beta\alpha}$ to be the sum
of evaluations at its points, zero for an unused pair.
Use power bases after identifying each $M_\alpha$ with
$\OO(\delta_\alpha-1)$, and compatible frames for products.
By Lemma~\ref{lem:hankel} we may do this separately in the
two colors. Let $E_+$ evaluate at the points grouped by
sending interval, and $E_-$ at the same points grouped by
receiving interval, on the Serre dual spaces. Both are block
diagonal with square Vandermonde blocks. The map
\eqref{eq:residual} is $E_-^{\mathsf T}\Pi E_+$, where $\Pi$
permutes the units between these orderings. Up to a nonzero
constant, its determinant is
\begin{equation}\label{eq:local-vdm}
      \prod_{\alpha\in C}
         \prod_{\substack{u<v\\u,v\ \mathrm{incident\ to}\ \alpha}}
                  (z_v-z_u),
\end{equation}
where $z_u$ is the point of unit $u$ in a fixed ordering.
Distinct points prove $D_C\ne0$.

More generally, choose a set $I$ of mixed intervals with
no unit joining two members. At $\alpha\in I$ reserve
$|\delta_\alpha|$ distinct points, using disjoint sets at
different intervals. For an $X$ assignment choose a subset
$S_\alpha$ of size $x_\alpha$ and assign its points to the
$X$ units there. For a $Y$ assignment use the complement
of a separately chosen subset $S'_\alpha$ of the same size.
Give all units not meeting $I$ fixed distinct points outside
these sets. No unit is assigned twice. By \eqref{eq:local-vdm}
the resulting evaluation matrix is diagonal and nonsingular:
a mismatch forces a repeated point at some $\alpha$, whereas
on the diagonal all points are distinct. Hence
\[
              r_C\ \ge\ \prod_{\alpha\in I}
                         \binom{x_\alpha+y_\alpha}{x_\alpha}.
\]
Taking a single mixed interval gives $r_C>1$. Under condition
(1) all mixed intervals in $C$ can be used at once.

Finally $D=\pm\prod_C D_C$ by the tight cuts. This product is
nonzero even if different blocks share letters. Separation
rank is submultiplicative, and a nonzero product has rank
one only if every factor does: by unique factorization every
divisor of $f(X)g(Y)$ is itself separated. Multiplying by
such a separated factor preserves rank. Under condition (2)
the remaining word matrices form a Kronecker product, so
their ranks multiply. Theorem~\ref{th:many} proves the result.
\end{proof}

\begin{corollary}[All products in rank three]\label{cor:three}
Let $n=3$ and assume \eqref{eq:size}. As in the introduction put
$p_1=-\delta_{12}$ and $p_2=-\delta_{23}$. Then
\[
        \coef=\begin{cases}
                    \binom{p_1+p_2}{p_1},&p_1,p_2\ge0,\\
                    0,&\text{otherwise}.
                  \end{cases}
 \qquad
 [q_1^h q_2^h\QS_{123}]\,\QS_{213}^{\,2h}\QS_{132}^{\,2h}
                   =\binom{2h}{h}\quad(h\ge1).
\]
\end{corollary}
\begin{proof}
The two simple intervals must receive $p_1,p_2$ units from $13$.
This is feasible exactly for $p_1,p_2\ge0$, and only $13$ can
be mixed. The second formula has $p_1=p_2=h$.
\end{proof}

\begin{example}[A long transfer]\label{ex:thin-five}
For $n=5$ the three factors below all have at least two descents:
\[
 [q_1q_2q_3q_4\QS_{45312}]\,\QS_{13542}\QS_{52341}\QS_{43125}=2.
\]
Indeed the only nonzero excesses are $\delta_{15}=2$,
$\delta_{12}=\delta_{45}=-1$. The intervals inside $24$
form a tight ideal. Its complement consists of the intervals
starting at $1$ or ending at $5$, a thin block with mixed
interval $15$. The two units go to $12$ and $45$.
\end{example}

\subsection{When the binomial choices interact}
Already in rank four a transfer can meet mixed intervals
at both ends. The loss of rank can be computed exactly.

\begin{proposition}[Rank four with balanced outer interval]\label{prop:four}
Let $n=4$ and assume \eqref{eq:size} and $\delta_{14}=0$.
Put
\[
       h=-\delta_{12},\quad k=-\delta_{34},\quad
       \mu=\delta_{13}-h,\quad \nu=\delta_{24}-k.
\]
If any of these four numbers is negative, the coefficient
is zero. Otherwise
\[
 \coef=
 \begin{cases}
   \binom{h+\mu}{\mu}\binom{k+\nu}{\nu},&\mu\nu=0,\\
   (h+1)(h+2),&\mu\nu>0.
 \end{cases}
\]
In the second case necessarily $\mu=\nu=1$ and $h=k$.
\end{proposition}
\begin{proof}
Separate $14$ by a tight cut. The other block is
\[
     12\xleftarrow[\ h\ ]{X}13\xrightarrow[\ \mu\ ]{Y}23
       \xleftarrow[\ \nu\ ]{X}24\xrightarrow[\ k\ ]{Y}34 .
\]
These flows are forced by the balances, so nonnegativity
is necessary and sufficient for allocation. If $\mu\nu=0$ at
most one interval is mixed. Otherwise use
$m_{il}\le m_{ij}+m_{jl}$ for $i<j<l$, true separately for
each inversion set. Splitting $14$ at $3$ and at $2$ gives
$h+\mu-k\le1$ and $k+\nu-h\le1$, proving the last assertion.

In this case the column sizes in \eqref{eq:residual} are
$h+1,h+1$ and the row sizes $h,2,h$. All strict containments
that contribute go directly from positive to negative
intervals. Thus, in power bases, Lemma~\ref{lem:hankel}
gives precisely the matrices
\[
 \begin{pmatrix}
       F_X&0\\ C_Y&G_X\\0&H_Y
 \end{pmatrix},
 \qquad (C_Y)_{ij}=c_{i+j},\quad (G_X)_{ij}=g_{i+j}
 \quad(0\le i\le1,\ 0\le j\le h).
\]
All four blocks are independent Hankel matrices (entries
constant on antidiagonals). A block with zero rows is omitted.
Let $v_i,w_j$ be the signed maximal minors of $F_X,H_Y$
obtained by deleting column $i,j$, respectively, with the
empty minor equal to one. Each list is linearly independent
as polynomials. Indeed a sum of evaluations at $h$ out of
$h+1$ fixed distinct points gives an $h$-by-$(h+1)$ Hankel
matrix of rank $h$ (a product of two Vandermonde matrices,
one square). Its kernel is spanned by the polynomial
of degree $h$ vanishing on those $h$ points. These cofactor vectors form
a basis by evaluation at the omitted points.

Up to sign the determinant is
\[
       \sum_{i,j=0}^h v_i w_j(c_i g_{j+1}-c_{i+1}g_j).
\]
The products $v_i g_l$ are independent, as are $w_j c_l$,
by independence of the blocks. In these lists the coefficient
matrix is square of size $(h+1)(h+2)$. A left null vector
$(z_{il})$ satisfies
$z_{i,j+1}=z_{i-1,j}$ for $0\le i\le h+1$, $0\le j\le h$,
with rows $-1,h+1$ understood to be zero. Thus each diagonal
is constant and meets a zero boundary row. This gives the
stated rank, including in characteristic two.
\end{proof}

For instance, for every $h\ge0$,
\begin{equation}\label{eq:four-powers}
  [q_1^{h+1}q_2^h q_3^{h+1}\QS_{4231}]\,\QS_{3142}^{\,2h+3}
                       =(h+1)(h+2).
\end{equation}
Indeed $a=(-h-1,1,-1,h+1)$ and the five excesses along
the path are $-h,h+1,-2,h+1,-h$, with $\delta_{14}=0$.
For $h>0$ the binomial upper bound $2(h+1)^2$ is strictly
larger. The constraint responsible for this difference is
the repeated entry on each antidiagonal, not cancellation
peculiar to characteristic two.

\section{Affine Grassmannian homology and affine Stanley functions}
\label{sec:affine}
Lapointe and Morse \cite{qpLapointeMorse} realized Grassmannian
three-point invariants and type~A fusion coefficients as
$k$-Littlewood--Richardson coefficients. Lam
\cite{qpLamAffine} identified the $k$-Schur basis at $t=1$
with the affine Grassmannian Schubert basis, and the Peterson
isomorphism of Lam and Shimozono \cite{qpLS} relates the
localized product to full-flag quantum multiplication.
Morse and Schilling \cite{morse2016crystal} count highest
weight factorizations for families of these coefficients.
Lee \cite[\S\S5--6]{qpLee} gives an algorithm for affine
Stanley expansion and distinguishes computation from finding
a positive formula. Here the correspondences are inputs:
we supply one determinant for a product of any length and
an odd-word count for an arbitrary affine Stanley index.
The parity test is global, not a local crystal condition.
All homology and quantum products
in this section are nonequivariant. References to results of
Lam and Shimozono \cite{qpLS} here and in Section~\ref{sec:applications}
use the numbering of the arXiv version.

\subsection{Products in binary window notation}
Let $n\ge3$, $k=n-1$ and write
$W_{\af}=S_n\ltimes Q^\vee$ with
$Q^\vee=\{\lambda\in\ZZ^n:\sum_i\lambda_i=0\}$.
Our convention for $x=u t_\lambda$ is
\[
             x(i)=u(i)+n\lambda_i,\qquad 1\le i\le n .
\]
Write $W_{\af}^-$ for the increasing windows, and
$\xi_x$ for the corresponding Schubert basis in
$H_*(\Gr_{\mathrm{SL}_n})$. The simple coroot coordinates of
$\lambda$ are
\[
             \partial(\lambda)_i=\sum_{j=1}^i\lambda_j
                         \qquad(1\le i<n).
\]
In particular a negative coordinate of $\partial(\lambda)$
is different from a negative entry of the window.

\begin{theorem}[$k$-Schur multiplication]\label{th:affine}
Let $x_e=u_e t_{\lambda^{(e)}}$ $(0\le e<r)$ and $z=w t_\nu$
be in $W_{\af}^-$. Set
\[
             d=\partial\left(\nu-\sum_{e=0}^{r-1}\lambda^{(e)}\right).
\]
In the usual $t=1$ specialization, with affine Grassmannian
indexing of the $k$-Schur functions,
\begin{equation}\label{eq:kschur}
 [s_z^{(k)}]\prod_e s_{x_e}^{(k)}
       =[\xi_z]\prod_e\xi_{x_e}
       =\begin{cases}
          \coef,& d\ge0,\\
          0,&\text{otherwise}.
        \end{cases}
\end{equation}
Thus a single layered determinant gives this coefficient.
\end{theorem}
\begin{proof}
The first equality is Lam's identification
\cite[Theorem~7.1]{qpLamAffine}. In the localized Peterson
isomorphism \cite[Theorem~9.2]{qpLS}, specialized at zero
equivariant parameters, $\xi_{u t_\lambda}$ maps to
$q^{\partial(\lambda)}\sigma^u$. Distinct indices have distinct
Laurent Schubert monomials as images. No information is lost
upon localization: multiplication by an antidominant translation
shifts the Schubert basis injectively \cite[Proposition~9.1]{qpLS}.
Comparing the coefficient of $q^{\partial(\nu)}\sigma^w$
proves \eqref{eq:kschur}, with the negative case following from
effectivity in the unlocalized quantum product.
\end{proof}

For binary windows, reduction to the finite data takes only
integer division, additions and subtractions. After the size
and effectivity tests, $2|d|\le rN$ regardless of the bit sizes
of the original entries. Thus Theorem~\ref{cor:rp} applies with
the window entries in binary, without expanding any affine
permutation into a reduced word. Conversely take
$\eta_i=2i-n-1$. Applying \eqref{eq:kschur} to $u t_\eta$,
$v t_\eta$ and target $w t_{2\eta}$ gives the ordinary coefficient
$c_{u,v}^{w,0}$. Thus exact $k$-Schur multiplication with
variable $k$ is already $\#\mathrm P$-hard on windows whose
entries have absolute value $O(n^2)$, by \cite{splitHY}.

\subsection{An arbitrary affine Stanley index}
Let $\widetilde F_y$ be the affine Stanley function indexed by
$y\in W_{\af}$, so that for $x\in W_{\af}^-$ the $\widetilde F_x$
are the affine Schur basis dual to $s_x^{(k)}$. Lam and
Shimozono \cite[Theorem~9.4 and Remark~9.1]{qpLS} give the
quantum formula for superregular translations and explain
how length-additive translation recovers the remaining
$j$-coefficients. We make the latter step explicit in type~A.
Only a sort, including a specified order on ties, is needed.

\begin{corollary}\label{cor:stanley}
Write $x=w t_\lambda\in W_{\af}^-$ and $y=u t_\nu\in W_{\af}$.
Sort the indices $i$ by increasing $\nu_i$, breaking ties by
\emph{decreasing} $i$. Let $v$ be the resulting list in one-line
notation. Then
\begin{equation}\label{eq:stanley}
       [\widetilde F_x]\,\widetilde F_y
                =c_{w,v}^{uv,\,\partial(v^{-1}\nu-\lambda)},
\end{equation}
where a negative degree coordinate means zero. In particular
the two-factor parity test suffices.
\end{corollary}
\begin{proof}
Let $j_x^y$ be the coefficient of the affine nilCoxeter element
$A_y$ in the noncommutative $k$-Schur function for $x$.
This is the left side of \eqref{eq:stanley}
\cite[Proposition~6.7 and Theorem~7.4]{qpLamAffine}.
By the Schubert action formula \cite[Theorem~6.3]{qpLS},
\[
          j_x^y=[\xi_{ya}]\xi_x\xi_a
 \quad\text{if }a,ya\in W_{\af}^-,\quad
                \ell(ya)=\ell(y)+\ell(a).
\]
Take $a=v t_\mu$ for any strictly increasing integral
zero-sum $\mu$, for example $\mu_i=2i-n-1$. Then
$ya=uv\,t_{\mu+v^{-1}\nu}$. Both windows are increasing.
To check length additivity use \cite[Lemmas~3.1--3.3]{qpLS}:
\[
 \ell(y)=\sum_{i<j}|\nu_i-\nu_j+[u(i)>u(j)]|,\qquad
 \ell(ya)-\ell(a)=\sum_{i<j}|\nu_i-\nu_j|+\ell(v)-\ell(uv).
\]
For the original pair $i<j$, its contribution to
$\ell(v)-\ell(uv)$ is $-[u(i)>u(j)]$ if $i$ comes first
in the sorted list and $+[u(i)>u(j)]$ otherwise. In the tie
case $j$ comes first. This gives exactly the difference between
the two absolute-value sums. Now apply \eqref{eq:kschur};
the auxiliary translation $\mu$ cancels.
\end{proof}

The reduction preserves the complexity distinction of
Theorems~\ref{cor:rp} and~\ref{th:bit} in both directions.
Indeed, as in the converse part of \cite[Theorem~9.4]{qpLS},
to recover $c_{f,g}^{h,0}$ set
$x=f t_\eta$, $y=h g^{-1}t_{g\eta}$ with $\eta_i=2i-n-1$.
The sort gives $v=g$ and the degree is zero. Thus both
affine problems admit the unary threshold and adaptive
algorithms, and both have the exact, parity and binary
threshold bounds of Theorem~\ref{th:bit}. For hardness even
windows with entries of absolute value $O(n^2)$ suffice.

\begin{example}
Take $x=321\,t_{(-2,0,2)}$ and $y=132\,t_{(-1,1,0)}$.
The latter has window $[-2,6,2]$, not increasing. The sort
gives $v=132$, so $uv=123$ and $d=(1,1)$. The coefficient
is $c_{321,132}^{123,(1,1)}=1$, also seen directly from the
quantum Monk edge $321\to123$.
\end{example}

\section{Partial flags and conformal blocks}\label{sec:applications}
\subsection{One lift for an entire product}
Let $I\subseteq\{1,\ldots,n-1\}$ be the nodes of the Levi,
so the retained dimensions of the partial flag are the indices
outside $I$. Write $W_I$ for the Young subgroup, $w_I$ for
its longest element, $W^I$ for the minimal right coset
representatives and $\sigma_I^u$ for the corresponding classes.
For $\bar d$ a nonnegative degree at the retained dimensions
form its lift $d$ as follows. Set $d_0=d_n=0$ and
$d_i=\bar d_i$ for $i\notin I$. Between successive prescribed
indices $a<b$ write $d_b-d_a=(b-a)h+t$, $0\le t<b-a$.
Use $b-a-t$ increments $h$ followed by $t$ increments $h+1$.
Set
\[
 I'=\{i\in I:2d_i-d_{i-1}-d_{i+1}=0\},
         \qquad w^*=w w_Iw_{I'}.
\]
All intermediate values lie between the two prescribed values.
The coroot $\lambda_i=d_i-d_{i-1}$ has
$\lambda_i-\lambda_j\in\{0,-1\}$ for $i<j$ in a common
Levi block. This is the Peterson--Woodward lift.

\begin{proposition}\label{prop:one-lift}
For $u_0,\ldots,u_{r-1},w\in W^I$ one has
\[
  [q^{\bar d}\sigma_I^w]\,
        \sigma_I^{u_0}\star\cdots\star\sigma_I^{u_{r-1}}
                =c_{\mathbf u}^{w^*,d}.
\]
In particular, one need not choose a degree or Schubert
index at any intermediate step.
\end{proposition}
\begin{proof}
For two inputs this is the comparison formula of
Peterson--Woodward \cite{woodward2005d}; see also
\cite[Proposition~2.10]{huang2015equivariant}. To justify one
lift for the entire product, use both Peterson isomorphisms
\cite[Theorems~9.2 and~10.16]{qpLS}. Write $\bar\eta$ for
the restriction of $\partial(\eta)$ to retained indices.
Choose an antidominant coroot $\eta$ constant on each Levi
block and increasing sufficiently steeply between blocks.
Such integral zero-sum vectors are obtained by scaling and
centering the block numbers. Then each $u_e t_\eta$ and
$w^* t_{r\eta+\lambda}$ is affine Grassmannian: within a
block the finite part increases wherever successive translation
entries agree.

In the parabolic quotient of affine homology a basis element
$\xi_{v t_\gamma}$ survives exactly when, for each $i<j$
in one Levi block,
\[
       \gamma_i-\gamma_j=-[v(i)>v(j)].
\]
This is the ideal description and projection criterion of
\cite[Lemma~10.1 and \S\S10.4--10.7]{qpLS}. Its image under
the localized parabolic map is then
$q^{\bar\gamma}\sigma_I^{v^I}$, where $v^I$ sorts each
block increasingly. The translation is uniquely determined
by $\bar\gamma$: within a block its entries are nondecreasing,
differ by at most one, and have prescribed sum. The displayed
inversions then determine $v$ from $v^I$. Thus different
survivors have different images.

The input classes survive, with images
$q^{\bar\eta}\sigma_I^{u_e}$. The unique index for the desired
output after the common shift is $w^*t_{r\eta+\lambda}$:
within a block $w_Iw_{I'}$ exchanges the two runs of equal
increments while preserving order within each run. Its
inversions are precisely the pairs across the jump.
The coefficient therefore equals that of this one index in
$\prod_e\xi_{u_e t_\eta}$. The full-flag isomorphism subtracts
$r\eta$ and gives the stated degree $d$. The argument uses
the quotient of affine homology, not a ring inclusion from
partial to full quantum cohomology.
\end{proof}

\subsection{A large coefficient at a single quantum parameter}
Use partitions in the $p$-by-$p$ square for $\Gr(p,2p)$,
writing $\sigma_\lambda$ for their classes. The corresponding
permutation has first $p$ values $i+\lambda_{p+1-i}$ and
increasing remaining values. Write $\delta=(p-1,p-2,\ldots,0)$,
$\nu=\delta+(1^p)$ and let $f^\mu$ count standard Young
tableaux of shape $\mu$.

\begin{proposition}\label{prop:staircase}
For every $\mu\vdash p$,
\[
        [q\,\sigma_\delta]\,\sigma_\nu\star\sigma_\mu=f^\mu .
\]
The lifted full-flag degree has only $d_p=1$ nonzero.
\end{proposition}
\begin{proof}
By the quantum Pieri rule \cite{qpBertram}, multiplication by
the full column $E=\sigma_{(1^p)}$ sends $\sigma_\lambda$ to
$\sigma_{\lambda+(1^p)}$ if $\lambda_1<p$, and otherwise to
$q\,\sigma_{(\lambda_2,\ldots,\lambda_p,0)}$. In particular
$E\star\sigma_\delta=\sigma_\nu$, and the only monomial
mapping to $q\,\sigma_\delta$ is $\sigma_\nu$. By associativity
we want the classical coefficient $[\sigma_\nu]\sigma_\delta
\sigma_\mu$. The skew diagram $\nu/\delta$ has one box in
each row and column, so its Littlewood--Richardson words of
content $\mu$ are precisely the lattice words of that content,
in bijection with standard tableaux of shape $\mu$. The degree
claim follows from the increment rule above.
\end{proof}

For $p=3$, $\mu=(2,1)$ the permutations are $246135,135246$;
the target $135246$ lifts to $351624$. Hence
\begin{equation}\label{eq:six-two}
      [q_3\QS_{351624}]\,\QS_{246135}\QS_{135246}=2 .
\end{equation}
For $p=2h$ and $\mu=(h,h)$ this family gives
$\binom{2h}{h}/(h+1)$, exponential in $h$ even with one
quantum step. It illustrates the difference between the
two input conventions for the threshold in Theorem~\ref{cor:rp}.

\subsection{Genus-zero conformal block ranks}
For $\mathfrak{sl}_p$ at level $\kappa\ge1$, present the
$n_{\mathrm{wt}}\ge3$ weights as partitions $\lambda^j$ with at
most $p-1$ rows of length at most $\kappa$. Define the rectangle
width and the signed degree shift by
\[
  w_{\mathrm{rect}}=\frac{1}{p}\sum_{j=1}^{n_{\mathrm{wt}}}|\lambda^j|,
  \qquad d_{\mathrm{cb}}=w_{\mathrm{rect}}-\kappa .
\]
If $w_{\mathrm{rect}}$ is not integral, the rank is zero by
the central character condition.

\begin{corollary}\label{cor:fusion}
The rank of the corresponding genus-zero conformal block is
the coefficient rank of a single layered determinant, with
the zero and empty cases understood as below. The unary
threshold and adaptive algorithms apply with $p,\kappa$ in unary.
\end{corollary}
\begin{proof}
For $d_{\mathrm{cb}}\ge0$, the cohomological form of Witten's
dictionary \cite[\S3.2, pp.~68--69]{qpBGM} gives the rank as
\[
 [q^{d_{\mathrm{cb}}}\sigma_{(\kappa^p)}]\,
  \sigma_{\lambda^1}\star\cdots\star\sigma_{\lambda^{n_{\mathrm{wt}}}}
         \star\sigma_{(\kappa)}^{\star d_{\mathrm{cb}}}
         \quad\text{in }QH^*(\Gr(p,p+\kappa)).
\]
The extra factor is a \emph{row} of length $\kappa$. For $d_{\mathrm{cb}}<0$
the same dictionary gives the classical coinvariant dimension,
the ordinary Littlewood--Richardson coefficient for output
$(w_{\mathrm{rect}}^p)$. Equivalently use the classical point
coefficient on $\Gr(p,p+w_{\mathrm{rect}})$, with answer zero
if a partition does not fit and one for $w_{\mathrm{rect}}=0$.
Apply Proposition~\ref{prop:one-lift}
and Theorem~\ref{th:many}. The number of extra factors is at
most $n_{\mathrm{wt}}\kappa$, so the size bound follows. This identifies ranks,
not conformal block bundles or connections.
\end{proof}

\begin{example}[Fifteen factors in rank six]\label{ex:forty-two}
Let $R=\sigma_{(p)}$ on $\Gr(p,2p)$. Transposing the full-column
rule shows that $R^{\star 2p}=q^p$: after $p$ steps one reaches
the square and each of the next $p$ steps removes a column with
a factor of $q$. Thus
\[
  [q^p\sigma_{(p^p)}]\,\sigma_{(1)}^{\star p^2}\star R^{\star 2p}
       = f^{(p^p)}
       =\frac{(p^2)!}{\prod_{i,j=1}^p(2p-i-j+1)}
\]
by ordinary Pieri and the hook-length formula. By
Corollary~\ref{cor:fusion} this is also the genus-zero
$\mathfrak{sl}_p$ rank at level $p$ for $p^2$ weights $(1)$
and $p$ weights $(p)$: the dictionary supplies the other $p$
rows. Here the lift has $d_i=\min(i,2p-i)$, with no output
permutation correction. For $p=3$ the identity becomes
\begin{equation}\label{eq:forty-two}
  [q_1q_2^2q_3^3q_4^2q_5\QS_{456123}]\,
            \QS_{124356}^{\,9}\QS_{126345}^{\,6}=42 .
\end{equation}
Both \eqref{eq:six-two} and \eqref{eq:forty-two} have $N=15$,
$H=2$ and $b=90$, but their coefficient ranks differ by a
factor of $21$.
\end{example}

\section{An exact interpolation example}\label{sec:checks}
We return to Example~\ref{ex:five}. The word count is two.
We now construct two rational maps through the same outside flags
and check the identity as a polynomial in \emph{both} outside
arguments. The data are obtained from flags rather than a rank
factorization of the word matrix.

For each root $\xi\in\{1,-2\}$ of $\xi^2+\xi-2=0$, put
$\tau_\xi=-5\xi/4$ and $L_\xi=\one+\xi(E_{51}+E_{52})$,
where $E_{ij}$ denotes a matrix unit. On the finite chart take
the frame
\[
        A_\xi(z)=L_\xi\left[
        \begin{pmatrix}3/2+\tau_\xi z&-1&1\\1&1&0\\2\tau_\xi&0&0\end{pmatrix}
                      \oplus\one_2\right].
\]
The second frame is
\[
   A_\xi(z)\big(\operatorname{diag}(z^{-1},1,z,1,1)-E_{13}/\tau_\xi\big).
\]
Its third column is constant, since the two terms of positive
degree cancel. The frame is regular and invertible at infinity.
The diagonal degrees $(-1,0,1,0,0)$ give $d=(1,1,0,0)$ and
the internal letter with indices $(1,3,0)$ has value $-1/\tau_\xi$.

At infinity take the outside coordinate flag in order
$(5,1,2,3,4)$. The second frame at infinity is already adapted.
At $e=0,1$ take the columns in order $(4,5,1,2,3)$ of
$N_e^{-1}$, where
\[
 N_e=\begin{pmatrix}
 1&0&0&0&0\\
 -2&3&e&e&0\\
 e&e&1&e&1\\
 0&0&0&1&0\\
 0&0&0&0&1
 \end{pmatrix}.
\]
Here $N_e A_\xi(e)$ factors as a lower unitriangular matrix
supported below the diagonal only in rows $4,5$ and columns
$1,2,3$, times an invertible upper matrix $T_e$.
For instance in the leading block the entries below the
diagonal vanish by $\xi^2+\xi=2$ and $2\tau_\xi=-5\xi/2$; subtracting the
first three rows from the last two by elimination leaves
position $54$ zero. The lower factor preserves the flag in
order $(4,5,1,2,3)$, proving \eqref{eq:adapted}. The two sets
of marked-letter values at this map are
\[
       X^e=\operatorname{diag}(T_e)^{-1}T_e,\qquad
       Y^e=(X^e)^{-1},
\]
with identity matrices at infinity.

Use the row order of \eqref{eq:graph-det} with internal rows
first in lexicographic order $(i,j,t)$, then marked rows in
order $(e,p,q)$ with $0<1<\infty$. Sort columns by sign, plus
first, then by $(i,j,k)$. Let $P_X,P_Y$ evaluate the two lists
of monomials of the signed word matrix $M$ at the two maps in
order $1,-2$. The comparison at these points and the
coefficient form of \eqref{eq:intro-interp} are
\begin{equation}\label{eq:check}
 P_Y M P_X^{\mathsf T}
       =\begin{pmatrix}-12/125&0\\0&3/125\end{pmatrix}=G_0,
 \qquad
 M=(M P_X^{\mathsf T})G_0^{-1}(P_Y M).
\end{equation}
The signed matrix has $4$ nonzero rows and $69$ nonzero columns,
with Smith factors $1,1,0,0$. Three columns vanish on reduction
modulo two. The check of \eqref{eq:check} uses all $276$
entries over $\mathbb Q$. It does not require an assumption
that the specially chosen outside flags are general.

\subsection{Reproducibility}
Four scripts accompany this paper. They are in the directory
\texttt{examples/quantum\_placements} of the public
\texttt{schubmult} repository \cite{schubmult}, at commit
\texttt{6ff7c42}:
\begin{center}\footnotesize
\url{https://github.com/matthematics/schubmult/tree/6ff7c4276f8e92e9fb5d62064c52df7996534af9/examples/quantum_placements}
\end{center}
Keep them in the same directory.

The accompanying \texttt{quantum\_layers.py} implements the
symmetric-difference recursion and binary elimination. It uses
only the Python standard library for the matching calculation.
With \texttt{schubmult} \cite{schubmult} installed, its
\texttt{--verify 3 4} option compares the complete polynomials
in $q$ for all ordered pairs of inputs and all targets in the
specified ranks. The adjacent case of \eqref{eq:hall} is
used before enumeration. The table counts terms satisfying
\eqref{eq:size}; parenthesized numbers are the nonzero counts.
\[
\begin{array}{crrr}
\toprule
 &d=0&|d|>0&\text{disagreements}\\
\midrule
 S_3&35\ (21)&154\ (24)&0\\
 S_4&1\,115\ (303)&34\,740\ (865)&0\\
\bottomrule
\end{array}
\]
The second file, \texttt{check\_layered\_trace.py}, runs with
SageMath's Python. It checks the two differential orders of
Example~\ref{ex:twotails}, computes the signed determinant by
cofactor expansion, checks its reduction against the parity
calculation and verifies \eqref{eq:check} exactly.

\smallskip\noindent\emph{A second implementation.}
The script \texttt{check\_cech\_monk.py} uses only standard Python
(3.10 or later). It imports neither of the first two scripts
nor a Schubert calculus package. Instead of building the graph,
it solves \eqref{eq:cech} in decreasing order of interval length
over $\FF_2$. At $ij$ the right hand side is already known
from longer intervals. Each power in $[a_i,a_j]$ gives a free
coefficient and each power strictly between $a_j$ and $a_i$
when $a_j<a_i$ gives an obstruction row. The exterior product
of the obstruction and evaluation rows gives the polynomial
whose coefficient rank is tested.

The reference computation uses the quantum Monk formula
\cite{fomin1997quantum}. For fixed $u$ let $P_v$ be its
product with $v$ in the finite quantum Schubert basis, starting
with $P_{\mathrm{id}}=\QS_u$. Let $M_i$ be multiplication by
the divisor $\QS_{s_i}$. For $a\le i<b$, the transposition
$t_{ab}$ of positions contributes to $M_i\QS_x$ with weight
$1$ for length change $1$, with weight $q_a\cdots q_{b-1}$
for length change $1-2(b-a)$, and otherwise not at all.
Whenever $P_x$ is known and
\[
       M_i\QS_x=\QS_v+\sum_{y\ne v}m_y\QS_y
\]
has just one unknown product $P_v$ on the right, with unit
coefficient, set $P_v=M_iP_x-\sum_{y\ne v}m_yP_y$.
The script checks that this isolates every class in the ranks
tested; no termination assertion in general rank is needed.

This second comparison agreed in all $36\,044$ cases of the
table. In $S_5$ it tested the union of all $504$ size-compatible
terms for $u=v=32154$ and all $25$ ordered terms of multiplicity
at least two found by the divisor calculation. The overlap is
the term of Example~\ref{ex:five}. Of these $528$ tests, $483$
gave zero, $20$ gave one and $25$ gave two, with no disagreement.
This is a selected test in $S_5$, not an exhaustive one.

\smallskip\noindent\emph{Interval formulas.}
With \texttt{--intervals} the same script compares the closed
formulas directly to iterated Monk tables, without using the
determinant. For Corollary~\ref{cor:three} it tests all
multisets of two through eight nonidentity inputs and all
size-compatible outputs and degrees ($24\,117$ cases).
For Proposition~\ref{prop:four} it takes two or three
nonidentity inputs up to order and imposes $\delta_{14}=0$
($62\,091$ cases). It also checks the interacting family
\eqref{eq:four-powers} for $0\le h\le6$ and
Example~\ref{ex:thin-five}.

\smallskip\noindent\emph{Two rank-six evaluations.}
The SageMath script \texttt{check\_many\_marks.py} evaluates
the determinants of \eqref{eq:six-two} and \eqref{eq:forty-two}
over $\FF_2[a]/(a^4+a+1)$, taking the binary digits of each
finite mark index as coefficients in the power basis, in
increasing order of degree. For the latter product the nine
divisors come first. With the assignments specified in the
script the $5$-by-$5$ and $48$-by-$48$ evaluation matrices
have ranks $2$ and $42$, respectively. These are exact finite
field lower bounds on the word ranks, not expansions of the
full word matrices. The comparison values were derived
independently by Pieri in Section~\ref{sec:applications}.

\section*{AI use declaration}
At the author's request, an AI assistant using the Copilot SDK in
VS Code developed the layered graph and rank algorithms
(Sections~\ref{sec:rule}--\ref{sec:consequences}), the proposed
comparison, point-transfer, boundary and trace-duality arguments
(Sections~\ref{sec:incidence}--\ref{sec:upper}), the thin-block
formulas (Section~\ref{sec:thin}), and the applications and
examples in Sections~\ref{sec:affine}--\ref{sec:checks}.
It drafted the manuscript and wrote the verification scripts.
Comments from another language model were used to identify
steps requiring more detail. The computations check examples;
they are not formal verifications of the geometric proof.

\begingroup
\raggedright
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\endgroup
\end{document}